\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The secondary exponent in small G\'al sums},
 pdfauthor={Tianqi Tang},
 pdfsubject={Small G\'al sums and mixed multiplicative energy},
 pdfkeywords={GCD sums, multiplicative energy, Ornstein--Uhlenbeck process},
 bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf1}
\newcommand{\CC}{\mathcal C}
\newcommand{\ep}{\varepsilon}
\newcommand{\sg}{\sigma}
\allowdisplaybreaks[2]
\newcommand{\mainpaper}{}
\newcommand{\speclean}[1]{}
\newcommand{\leanref}[1]{\par\smallskip\noindent{\small Lean\quad\texttt{#1}}\par}
\title{The secondary exponent in small G\'al sums}
\author{Tianqi Tang\\[3pt]
  \normalsize University of California San Francisco\\
  \normalsize\href{mailto:Tianqi.Tang@ucsf.edu}{\texttt{Tianqi.Tang@ucsf.edu}}}
\date{2026}

\begin{document}
\maketitle
\begin{abstract}
De la Bret\`eche, Munsch and Tenenbaum determined the leading exponent
$\eta$ for two minimum GCD sums over probability weights on $\{1,\ldots,N\}$,
leaving a gap of three powers of $\log\log N$.
We prove that both minima are
$(\log N)^\eta(\log\log N)^{s_*+o(1)}$ with
$0.819638059961<s_*<0.822094344657$.
The same exponent $s_*$ governs a transition in the $N\times N$
multiplication table: among all choices of
$N(\log N)^{-\eta}(\log\log N)^{-s+o(1)}$ rows (keeping all columns),
the minimum ratio of off-diagonal to diagonal product coincidences has
a piecewise linear exponent in $\log\log N$ that changes sign at $s_*$.
Our proof identifies $s_*$ with a variational rate for two correlated
Ornstein--Uhlenbeck paths constrained to stay positive. Prime counts
near the two ends of the range contribute two copies of this path
problem, while fixing the total number of prime factors adds a third,
explicit term. For the matching upper bounds, we construct integer sets
directly from near-optimal path events. Both main theorems and the
numerical bounds have been formally verified in Lean~4.
\end{abstract}

\section{Introduction and main results}
For a positive integer $N$ let $[N]=\{1,\ldots,N\}$. Write $(i,j)$
for the greatest common divisor of $i$ and $j$. For a nonnegative
probability vector $x$ on $[N]$, set
\[
 W(x)=N\sum_{i,j\le N}x_i x_j\frac{(i,j)}{i+j},\qquad
 V_N=\inf_x W(x),\qquad T_N=\inf_x N\sum_{i,j\le N}x_i x_j\frac{(i,j)}{\sqrt{ij}} .
\]
Let $L=\log N$, $T=\log L$, $n=\log T$. All logarithms are natural.
De la Bret\`eche, Munsch and Tenenbaum (DMT)
\cite[Theorem 1.1]{dmt} proved
\[
               L^\eta\ll V_N\le \tfrac12 T_N\ll L^\eta T^3 ,
\]
where $\eta=0.166563\ldots$ is given by
\[
 z(1+z)=u,\quad 0<u<1,\quad z>0,\qquad
 \eta=1-u+u\log u=2u\log(1+z)-z^2.
\]
The left side decreases and the right side increases on $0<u<1$,
specifying $u=0.481545\ldots$ uniquely. This leaves open whether $V_N$
and $T_N$ have a sharp exponent of $T$, and whether the choice of
denominator shifts it.

\begin{theorem}[Small G\'al sums]\label{th:main}
Both limits exist and
\[
             \lim_{N\to\infty}\frac{\log V_N-\eta T}{n}
           = \lim_{N\to\infty}\frac{\log T_N-\eta T}{n}=s_* .
\]
Equivalently,
\begin{equation}\label{eq:theorem}
              V_N=L^\eta T^{s_*+o(1)},\qquad
              T_N=L^\eta T^{s_*+o(1)} .
\end{equation}
The common exponent is given by \eqref{eq:value} and satisfies
$0.819638059961<s_*<0.822094344657$.
\end{theorem}

\paragraph{The Gaussian variational problem.}
To specify $s_*$ independently of the arithmetic minima, we use a
pair of Gaussian processes. The constants used in the change of measure are
\[
 a=-\log u,\quad b=\log(1+z),\quad q=a/b,\quad
 \sg=\frac{a}{a+b},\quad \rho=\frac{z}{1+z},\quad D=1+\frac{2}{q}.
\]
In particular $-\log z=a+b$, $\rho=z^2/u$ and $(a+2b)u=1-z$.
Let $X$ be the Ornstein--Uhlenbeck (OU) process
$dX=-X\,dt/2+dB$ starting at $1$. Give a second copy $Y$ the same
initial condition and Brownian driver $B'$ with
$d\langle B,B'\rangle_t=\rho\,dt$. The two drivers form a bivariate
Brownian motion. For positive integers $h$ put
\[
 A_h=\{\min_{0\le t\le h}X(t)>0,\ X(h)>1\},\qquad
 C_h=\inf_{f\ge0,\ {\rm supp}\,f\subset A_h}
      \frac{\E[f(X)f(Y)]}{(\E f(X)^\sg)^{2/\sg}} .
\]
Here $f$ ranges over bounded measurable functions vanishing off $A_h$
(up to marginal null sets) with positive denominator; by truncation,
the infimum is unchanged over arbitrary nonnegative measurable functions
of finite numerator. Define
\begin{equation}\label{eq:value}
 \lambda=\inf_{h\in\mathbb N,\ h\ge1}\frac{\log C_h}{h},
 \qquad \kappa=\frac1q+2\lambda,\qquad s_*=\frac{\kappa}{D}.
\end{equation}
Lemma~\ref{lem:restart} shows that this infimum is in fact a limit.
Conceptually, the $1/q$ term is the cost of prescribing the total number
of prime factors, while prime counts near the bottom and top of the
range contribute one copy of $\lambda$ each.

\paragraph{From weights to a prescribed number of rows.}
For $B\subseteq[N]$ let $E^*(B)$ count the ordered pairs of cells
$(i,j),(i',j')\in B\times[N]$ such that $ij=i'j'$ and $i\ne i'$.
For $1\le d\le N$ write
\[
 \mathcal E_N(d)=\min_{|B|=d}\frac{E^*(B)}{Nd},
 \qquad d_C(N)=\max\{1\le d\le N:\mathcal E_N(d)\le C\}\quad(C>0).
\]
There are $Nd$ diagonal pairs. For two rows $i,i'$ put $g=(i,i')$.
The columns of a coincidence have the form $(ki'/g,ki/g)$, so
these rows give exactly $\lfloor Ng/\max(i,i')\rfloor$ coincidences.
This connects the problem to uniform weights in Theorem~\ref{th:main}.
When collisions are rare, the diagonal alone can conceal their order
of magnitude.

\begin{theorem}[Mixed multiplicative energy]\label{th:mixed}
Fix $s\in\mathbb R$. For every sequence of integers
$d=d_N=NL^{-\eta}T^{-s+o(1)}$ we have
\begin{equation}\label{eq:curve}
 \mathcal E_N(d)=T^{\Phi(s)+o(1)},\qquad
 \Phi(s)=
 \begin{cases}
     \kappa-Ds & s<s_*,\\
     -(s-s_*)/(1-\eta)& s\ge s_* .
 \end{cases}
\end{equation}
For every fixed $C>0$, $d_C(N)=NL^{-\eta}T^{-s_*+o(1)}$.
\end{theorem}

Adding back the diagonal gives
\begin{equation}\label{eq:mix}
           1+\mathcal E_N(d)=T^{(\kappa-Ds)_++o(1)},
           \qquad x_+=\max(x,0).
\end{equation}
For example, at $d\asymp NL^{-\eta}$ the minimum excess has
exponent $\kappa>3/2$, and reducing the row count to
$NL^{-\eta}T^{-s_*+o(1)}$ brings this exponent to zero (see
Figure~\ref{fig:curve}). Section~\ref{sec:future} discusses the finer
question of whether $\mathcal E_N(d)$ remains bounded at the critical
row count itself.

\begin{figure}[t]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(270,132)(-135,-62)
  \linethickness{0.5pt}
  \put(-118,0){\vector(1,0){236}}
  \put(0,-54){\vector(0,1){114}}
  \put(121,-3){\footnotesize $s-s_*$}
  \put(-24,56){\footnotesize $\Phi(s)$}
  \put(-80,-2){\line(0,1){4}}
  \put(80,-2){\line(0,1){4}}
  \put(-2,36){\line(1,0){4}}
  \put(-2,-36){\line(1,0){4}}
  \put(-93,-12){\scriptsize $-0.3$}
  \put(72,-12){\scriptsize $+0.3$}
  \put(5,33){\scriptsize $+0.5$}
  \put(-24,-39){\scriptsize $-0.5$}
  \put(-9,-10){\scriptsize $0$}
  \linethickness{1.1pt}
  \qbezier(-96,47.5)(-48,23.75)(0,0)
  \qbezier(0,0)(53.3,-17.3)(106.7,-34.6)
  \put(0,0){\circle*{3.5}}
  \put(-124,10){\footnotesize slope $-D \approx -1.83$}
  \put(14,-46){\footnotesize slope $-1/(1-\eta) \approx -1.20$}
  \put(-98,52){\scriptsize\textit{dense ($s<s_*$)}}
  \put(52,8){\scriptsize\textit{sparse ($s>s_*$)}}
\end{picture}
\caption{The off-diagonal collision exponent $\Phi(s)$ from
Theorem~\ref{th:mixed} as a function of $s-s_*$. For $s<s_*$, off-diagonal
collisions dominate the diagonal; for $s>s_*$, they become negligible
compared with the $Nd$ diagonal pairs.}
\label{fig:curve}
\end{figure}

\paragraph{Prior work.}
DMT \cite[Section 7]{dmt} identified the leading density exponent in
the mixed problem, and we build on their prime-factor optimization,
including their local upper-bound restrictions and the global divisor
test \cite[(2.4)]{dmt}. Pouly \cite[Theorem 1.2(2)]{pouly1}
encounters the same root $u$ in harmonic sampling and factor recovery.
In his short-interval multiplication table result
\cite[Theorem 1.3]{pouly2}, all factors in the energy come from the same
subset, whereas in Theorem~\ref{th:mixed} every column is kept.

For correlated Gaussian vectors, Chen, Dafnis and Paouris
\cite[Theorem 1(ii)]{cdp} establish a reverse H\"older inequality under
a covariance condition. Here $\rho<1-\sg$; moreover, when the same test
is applied to both copies, conditional independence and Jensen's
inequality already give an unrestricted infimum of~$1$ (attained by
constants), so the support constraint $A_h$ is what forces a nontrivial
exponential rate. Related tensorization arguments appear in
reverse hypercontractivity \cite[Lemma 5.4]{mos}; for indicator tests,
the numerator is the second moment of a conditional probability, known
as $2$-stability \cite[Section 4.3]{yu}. Mallein and Mi{\l}o\'s
\cite[Theorem 1.6]{mm} study conditional survival above a random OU
boundary, whereas our problem applies the same test to two correlated
paths and minimizes the normalized joint expectation over all tests
supported on $A_h$.

\paragraph{Overview of the proof.}
Any weight of small GCD energy concentrates on integers with roughly
$uT$ distinct prime factors whose cumulative counts satisfy a one-sided
barrier at every prime cutoff. Testing these counts jointly against
divisors produces a pair of correlated Poisson vectors with a shared
component. On geometric scales near both ends of the prime range, the
normalized cumulative counts converge to a stationary OU pair; a
relative local limit estimate lets the test vary with $N$ even on
exponentially rare events.

Sections~\ref{sec:gauss} and~\ref{sec:compute} develop the Gaussian
variational problem and link independent blocks to a single continuous
path. Section~\ref{sec:arithmetic} proves the arithmetic lower bound,
and Sections~\ref{sec:build}--\ref{sec:upper} construct matching integer
sets from near-optimal block events, settling Theorem~\ref{th:main} and
\eqref{eq:mix}. Section~\ref{sec:sparse} resolves the sparse regime
$s\ge s_*$ below the diagonal by excluding an initial range of primes in
the construction and, for the converse, extracting a common set of
avoided primes to feed into two divisor estimates. Finally,
Section~\ref{sec:numeric} proves the numerical bounds on $\lambda$ and
$s_*$.

\section{Gaussian blocks}\label{sec:gauss}
For any symmetric joint law $M$ with equal marginals $\mu$, write
$\CC(A)$ for the same variational infimum over tests supported on an
event $A$. In every case below, the two copies are conditionally
independent and identically distributed given a common random input, so
\begin{equation}\label{eq:psd}
             \int f(x)f(y)\,dM(x,y)\ge\left(\int f\,d\mu\right)^2
\end{equation}
for every bounded measurable real $f$, the difference being a variance. For correlated
Gaussians, we take a shared standard noise scaled by $\sqrt\rho$ plus
two independent private noises scaled by $\sqrt{1-\rho}$.

For a product of independent blocks, averaging a test over any unused
blocks lowers the numerator and raises the denominator: by
\eqref{eq:psd} (or conditional Jensen on the common noise) the discarded
joint kernel dominates its independent version as a quadratic form,
while concavity of $t\mapsto t^\sg$ increases the denominator. Since
orthogonal projections of correlated standard Gaussian vectors onto a
common subspace and its complement are jointly independent, the same
reduction applies to any Gaussian projection whenever the support
constraint depends only on the retained coordinates.

\begin{lemma}\label{lem:product}
Suppose two independent pairs of blocks each admit the common-input
representation above. For events $A_1,A_2$ of positive marginal
probability, $\CC(A_1\times A_2)=\CC(A_1)\CC(A_2)$.
\end{lemma}
\begin{proof}
Write the two copies in block $i$ as $\xi_i(U_i,V_i)$ and
$\xi_i(U_i,V_i')$ with independent $U_i,V_i,V_i'$. For bounded $f\ge0$,
set
\[
   \|f\|_{\sg,i}=(\E f(\xi_i(U_i,V_i))^\sg)^{1/\sg},\qquad
   Q_i(f)=\E_{U_i}(\E_{V_i} f(\xi_i(U_i,V_i)))^2.
\]
We first note the reverse Minkowski inequality
$\|\E_v f_v\|_{\sg,2}\ge \E_v\|f_v\|_{\sg,2}$ for nonnegative $f_v$:
putting $R(v)=\|f_v\|_{\sg,2}$, applying H\"older to
$\E_v[f_v(y)^\sg R(v)^{1-\sg}]$ at fixed $y$, and integrating in $y$
gives $\E R\le \|\E_v f_v\|_{\sg,2}^\sg (\E R)^{1-\sg}$.

Now let $w$ be a test on $A_1\times A_2$, and define
$g(x)=\|w(x,\cdot)\|_{\sg,2}$ and $h_u(y)=\E_v w(\xi_1(u,v),y)$. Then
$g$ is supported on $A_1$, each $h_u$ is supported on $A_2$, and Fubini
with the inequality above gives
\[
 \begin{aligned}
 Q_{12}(w)&=\E_u Q_2(h_u)
  \ge\CC(A_2)\E_u\|h_u\|_{\sg,2}^2\\
 &\ge\CC(A_2)\E_u(\E_v g(\xi_1(u,v)))^2
  \ge\CC(A_2)\CC(A_1)\|w\|_{\sg,12}^2 .
 \end{aligned}
\]
Product tests give the reverse inequality.
\end{proof}

\paragraph{A finite extension.}
On finite sets the identity $\CC(A_1\times A_2)=\CC(A_1)\CC(A_2)$ holds
for arbitrary real positive semidefinite matrices $M_i$ and strictly
positive weights $\mu_i$, even without a common-noise representation.
Minimize $Q(f)=f^\top M f$ over $f\ge0$ with $\sum\mu_j f_j^\sg=1$; by
compactness a minimizer $x$ exists. Because the superlevel set
$\{f\ge0:\sum\mu_j f_j^\sg\ge1\}$ is convex, any normalized $y\ge0$ and
$t>0$ satisfy $Q(x+ty)\ge(1+t)^2 Q(x)$. Expanding, dividing by $2t$,
and letting $t\downarrow0$ gives $x^\top M y\ge Q(x)$. By scaling, the
linear functional $y\mapsto x^\top M y$ dominates $Q(x)\|y\|_\sg$ on the
nonnegative cone and therefore has nonnegative coefficients. Applying
these two supporting functionals successively to the rows and columns of
any nonnegative test $w$ dominates $Q_1(x_1)Q_2(x_2)\|w\|_{\sg,12}$, and
Cauchy--Schwarz for $M_1\otimes M_2$ yields the lower bound whenever
both minima are positive (otherwise it is trivial).

\begin{lemma}\label{lem:restart}
The limit of $h^{-1}\log C_h$ equals $\lambda$. For every $\ep>0$ there
are a fixed integer $h$, constants $\delta>0$, $M_0<\infty$, and an
event $F$ of the driving path $W$ up to Brownian time $e^h-1$, such that
\begin{align}
 &\delta<\frac{1+W(t)}{\sqrt{1+t}}<M_0\quad(0\le t\le e^h-1),\qquad
                 \frac{1+W(e^h-1)}{e^{h/2}}>1+\delta
                         \quad\text{on }\overline F,\label{eq:margin}\\
 &P=\PP(W\in F)>0,\quad Q=\PP((W,W')\in F\times F)>0,\qquad
 \frac1h\log\frac Q{P^{2/\sg}}\le\lambda+\ep. \label{eq:event}
\end{align}
Here $W,W'$ have correlation $\rho$. The event can be taken open with
boundary of Wiener measure zero, for the uniform norm.
\end{lemma}
\begin{proof}
The OU path from $x$ can be written $e^{-t/2}(x+W(e^t-1))$ in law,
simultaneously for the pair. We use this time change as the formal definition of the OU law. On
unit $i$, with $0\le v\le e-1$, put
\[
 W_i(v)=e^{-i/2}\{W(e^i(1+v)-1)-W(e^i-1)\}.
\]
These Brownian innovations are independent across units. They are
observable because
\[
 X(i+t)=e^{-t/2}(X(i)+W_i(e^t-1)),\quad
 W_i(v)=\sqrt{1+v}\,X(i+\log(1+v))-X(i).
\]
The common and private coefficients are $\sqrt\rho$ and
$\sqrt{1-\rho}$ for each copy.
Starting the next interval at a value at least one only increases its whole path for
the same innovations. Thus products of restarted tests give
$C_{h+j}\le C_h C_j$. Also $1\le C_h\le e^{Bh}$ for a fixed constant
$B$, by \eqref{eq:psd} and repetition of the unit event. The limit
follows by subadditivity.

For large $h$ take a test with $\E f^\sg=1$ and energy $\le2 C_h$.
Its mean is at most $\sqrt{2C_h}$. The parts with $f<e^{-Kh}$ or
$f>e^{Kh}$ have total $\sg$-mass $o(1)$ by these bounds for $K$
sufficiently large. A dyadic level has $\sg$-mass $\gg 1/h$.
On that level the ratio for its indicator is at most $O(h^{2/\sg})C_h$.
By inner regularity choose a compact subset of this level in the open
event $A_h$ retaining at least half its probability. Enlarge the compact
set by a sufficiently small open radius, maintaining the strict margins
and increasing the joint probability by at most a factor two. The
radius may avoid atoms of the distance. This proves the claim.
\end{proof}

\section{Approximating the path cost by discrete observations}\label{sec:compute}
We need a lower bound even if positivity is imposed only at selected
times, with a small negative tolerance. We give the quantitative block
comparison here so that \eqref{eq:value} also has approximations from below.

For integer $h\ge1$, let $F_h$ denote the infimum for OU started at
$h$, required to be positive throughout $[0,h]$ with no further condition
at the last time. Let $F_{h,m}$ require positivity only at
$t=jh/2^m$, $1\le j\le 2^m$. We use the same functional and the same
correlation $\rho$. Then
\begin{equation}\label{eq:free}
  F_{h,m}\uparrow F_h\quad(m\to\infty),\qquad
  \lim_{h\to\infty}h^{-1}\log F_h=\lambda .
\end{equation}

\paragraph{Passing to continuous time.}
For any test $f$ with $\E f^\sg=1$ and numerator at most $E_0$, the loss
of $\sg$-mass on deleting an event $D_0$ is at most
\begin{equation}\label{eq:delete}
           E_0^{\sg/2}\PP(D_0)^{1-\sg}
\end{equation}
by H\"older and \eqref{eq:psd}. Deleting does not increase the numerator.
The grid events decrease to the continuous event modulo a null set, by
the Brownian minimum law. Let $D_m$ denote grid survival without
continuous survival. By monotonicity in the starting height,
$F_{h,m}\le F_h\le C_h$. Apply \eqref{eq:delete} with $E_0=2C_h$ to
a minimizing sequence for $F_{h,m}$. For all sufficiently large $m$,
\[
 F_h\big(1-(2C_h)^{\sg/2}\PP(D_m)^{1-\sg}\big)^{2/\sg}
 \le F_{h,m}\le F_h .
\]
The grid infimum is unchanged
when restricted to functions of the observed values, by Gaussian projection.
The same argument gives convergence at fixed $h,m$ if the wall at
the grid points tends to zero from below.

\paragraph{Forgetting the initial height.}
Clearly $F_h\le C_h$. Take a normalized test for $F_h$ with numerator
at most $2F_h$. For large integer $h$, consider $\lceil\sqrt h\rceil$
consecutive integer times starting at $\lceil4\log h\rceil$. Their means
are at most~$1$ and the variance of their sum is $O(\sqrt h)$ by the OU
covariance, so the probability that all of them exceed $M=h^{1/3}$ is at
most $\exp(-c h^{7/6})$. On $[h-1,h]$ take $h^2$ equal time steps; since
each conditional variance is at least $1/(2h^2)$, the probability that
all right endpoints fall in $[0,1/h]$ is at most $(1/\sqrt\pi)^{h^2}$.
Applying \eqref{eq:delete} (with $E_0=2F_h\le2C_h$) and pigeonholing
over the $O(h^{5/2})$ pairs gives fixed times $i,j$ from the two lists
such that
\[
          \E f^\sg \ind_{\{X_i\le M,\ X_j\ge1/h\}}\gg h^{-5/2}.
\]
Restrict $f$ to this event and average over all innovations outside
$[i,j]$. By monotonicity, the resulting test in the middle innovations
is supported on paths started at $M$ that stay positive and end at
least $1/h$, and by projection its ratio is at most $h^{O(1)}F_h$.
On a unit interval started at $x>0$, the killed density of $e^{1/2}X_1$
on $y>0$ is $\varphi_{e-1}(y-x)-\varphi_{e-1}(y+x)$, where $\varphi_v$
is the centered normal density of variance $v$. We can therefore prefix
a positive unit piece from $1$ to $\ge M$ of probability $\ge e^{-O(M^2)}$
and append a positive unit piece from $1/h$ to $>1$ of probability
$\gg1/h$. Products of these tests are feasible by monotonicity and add
only an $\exp(o(h))$ factor. Padding to integer time $h+4$ with
$O(\sqrt h+\log h)$ pieces of length in $[1,2]$ (each having uniformly
positive probability) yields $C_{h+4}\le e^{o(h)}F_h$, proving
\eqref{eq:free}.

\paragraph{Discarding a small fraction of high starts.}
For fixed $h,m$, consider a stationary OU pair observed over $k$ blocks
of length $h$ at the grid times within each block, with lower barrier
$-\delta$ ($\delta\ge0$). Both the stationary initial values and the
driving increments have correlation $\rho$. Write $J_{k,h,m}(\delta)$
for the infimum of the quotient over normalized observable tests
($\E f^\sg=1$) supported on $X_{jh/2^m}\ge-\delta$ for
$0\le j\le k2^m$. Set
\[
       B=100,\qquad K=1000(B+1)/(1-\sg).
\]
Repeating the unit construction (whose single-path probability exceeds
$10^{-3}$ by the killed density above, while $\sg>1/2$) gives
$F_{h,m}\le C_h\le e^{Bh}$. We claim that for $h>K$ and any sequence
$\delta_k\ge0$ tending to zero,
\begin{equation}\label{eq:grid}
 \liminf_{k\to\infty}\frac{\log J_{k,h,m}(\delta_k)}{kh}
 \ \ge\
       (1-K/h)\frac{\log F_{h,m}}h-\frac{2\log 2}{\sg h}.
\end{equation}
Fix a normalized test at tolerance $\delta=\delta_k$ with quotient $J$;
we may assume $J\le e^{2Bkh}$, as larger values trivially satisfy
\eqref{eq:grid}. The covariance matrix of the $k$ block-starting values
has row sums less than~$5$, so diagonalizing shows that the squared
Euclidean norm of the starting vector has exponential moment at $1/20$
bounded by $2^{k/2}$. Hence the probability that more than $Kk/h$ starts
exceed $h$ is at most $2^{k/2}\exp(-Kkh/20)$. By \eqref{eq:delete},
discarding this event retains at least half the $\sg$-mass for large
$k$. Pigeonholing over the at most $2^k$ choices of exceptional indices
gives a fixed subset of size at most $Kk/h$ such that restricting to
all remaining starts being at most $h$ keeps mass at least $2^{-k-1}$.
Projecting onto the driving innovations of those good blocks leaves a
test supported on a product of independent block events started at $h$
with barrier $-\delta$ (since each actual start was at most $h$).
Lemma~\ref{lem:product} then gives
\[
     J\ \ge\ 2^{-2(k+1)/\sg}
             F_{h,m}(-\delta)^{k(1-K/h)},
\]
where $F_{h,m}(-\delta)$ is the relaxed infimum, proving \eqref{eq:grid}.

In particular, the right sides of \eqref{eq:grid} are lower bounds on
$\lambda$ (a stationary test can restrict the initial value to $\ge 1$,
apply a restarted test of length $kh$ at bounded extra cost, and project
onto the grid), and by \eqref{eq:free} their supremum equals $\lambda$.

\paragraph{Finite-dimensional approximation.}
These lower bounds can be approximated to any accuracy by finite
Gaussian integration and finite optimization. Let $r$ denote the joint
grid density relative to the product of its marginals; $r$ is positive
and continuous. Restricting grid values to a compact box (controlling
the tail loss via \eqref{eq:delete}) and partitioning the allowed region
into fine cells replaces a test by its cell averages. This increases the
denominator and changes the numerator by at most the maximal ratio
$R_0=\max_{i,j}\sup_{C_i\times C_j}r/\inf_{C_i\times C_j}r$ over pairs
of cells, which tends to~$1$ by uniform continuity. Writing $Z$ for the
resulting finite minimum on the simplex $w_i=\mu_i f_i^\sg$ and $b_0<1$
for the lost-mass bound \eqref{eq:delete} with $E_0=2e^{Bh}$ gives
$(1-b_0)^{2/\sg}Z/R_0\le F_{h,m}\le Z$. In the other direction,
multiplying $\ind_{A_h}$ by nonnegative rational step functions on
rational boxes of finitely many rational-time Brownian observations
yields dense upper bounds. Both integrals are evaluated on nested grids
retaining the terminal threshold: for one path, the difference $p_m$
between grid survival and continuous survival (computed by reflection)
tends to~$0$, so the probability of missing a crossing on either path is
at most $2p_m$ by a union bound.

\section{The arithmetic lower bound}\label{sec:arithmetic}
Put $R=W(x)/L^\eta$. We may assume $R\le T^B$ for an arbitrarily
large fixed $B$, depending on $s$ and the upper bound for $\lambda$.
When $x$ is uniform on $B_0\subset[N]$ of size $d$, we use
\begin{equation}\label{eq:transfer}
  1+E^*(B_0)/(Nd)
   =\frac1{Nd}\sum_{m,m'\in B_0}
     \left\lfloor\frac{N(m,m')}{\max(m,m')}\right\rfloor
   \ \ge\ \frac{dW(x)}{2N}.
\end{equation}
The floor is at least half its argument.

\subsection{Which paths must be retained?}
The gcd identity and Cauchy--Schwarz give
\begin{equation}\label{eq:dual}
 \sum_m x_m\sum_{c\mid m}w_c
  \le(2W(x))^{1/2}\left(\sum_{c\le N}w_c^2/\varphi(c)\right)^{1/2},
 \qquad \sum_m x_m^2\le2W(x)/N.
\end{equation}
For $t\in[0,T]$ let $\omega_t(m)$ count distinct prime divisors
$P\le\exp(e^t)$ of $m$ and let $\omega=\omega_T$.
For some $C=C(B)$, a set of $x$-mass at least $3/4$ satisfies
\begin{equation}\label{eq:wall}
   |\omega(m)-uT|\le Cn,\qquad
   \omega_t(m)\le ut+Cn\quad(0\le t\le T).
\end{equation}
Here are the details. Use $w_c=\mu_{\rm Mob}^2(c)z^{\omega(c)}$ with
$\mu_{\rm Mob}$ the M\"obius function. The Euler product is bounded by
$\prod_{P\le N}(1+z^2/(P-1))\ll e^{z^2T}$, so
$\sum x_m e^{b(\omega(m)-uT)}\ll\sqrt R$.
For the lower tail,
$\sum_{m\le N} u^{\omega(m)}\ll N L^{u-1}$ follows from the Euler
bound on the harmonic sum and expansion of $\log m$ as in the next
paragraph. Thus the count below $uT-Cn$ is $O(N L^{-\eta}T^{-a C})$.
By \eqref{eq:dual} it has negligible mass for $C$ large. Similarly we
may discard $m<N/L^2$ and $\Omega(m)>5T$, using
$\sum_{m\le N}(3/2)^{\Omega(m)}\ll NL^{1/2}$ by expansion in nonnegative
divisor coefficients. Here $\Omega$ counts with multiplicity.

For each integer $j\in[0,T]$ we use \eqref{eq:dual} with
\[
 P_j=\exp(e^j),\qquad Y=N L^{-2}P_j^{-5T},\qquad
 w_c=\ind_{c\ge Y} z^{\omega_j(c)}u^{(\omega(c)-\omega_j(c))/2}.
\]
Retaining in $c$ all prime powers above $P_j$ and any squarefree
subproduct of the rest gives a divisor sum at least
$(1+z)^{\omega_j(m)}u^{(\omega(m)-\omega_j(m))/2}$ on the retained rows.
For $g(c)=z^{2\omega_j(c)}u^{\omega(c)-\omega_j(c)} c/\varphi(c)$, put
$H=\exp(z^2 j+u(T-j))$. The Euler product bounds
$\sum_{c\le N}g(c)/c\ll H$. In fact
\[
            \sum_{c\le N}w_c^2/\varphi(c)\ll T e^{j-T}H.
\]
For $Y\le\sqrt N$ this follows immediately. Otherwise
$g(c)\le2g(c/P^r)$ for $P^r\mid c$, and expansion of
$\log c=\sum_{P^r\mid c}\log P$ with Chebyshev's bound yields
$\sum_{c\le X}g(c)\log c\ll XH$ for $X\le N$. Each dyadic interval
above $Y$ contributes $O(H/L)$ and there are $O(T e^j)$ such intervals.
Consequently
\[
 \sum_{\rm retained}x_m
  \exp\big((b+a/2)(\omega_j(m)-uj)-(a/2)(\omega(m)-uT)\big)
   \ll\sqrt{RT}.
\]
After the upper bound on the terminal count, sum the exceptional masses
over $O(T)$ integers and use monotonicity. This proves \eqref{eq:wall}.

\subsection{A test of all the counts}
Partition the primes up to $N$ in increasing order into $r=O(n)$ bands,
with $h_i=\sum_{P\text{ in band }i}1/(P-1)\ge1$ and
$\sum h_i=T+O(1)$ by Mertens' theorem. Constants in $O(n)$ may depend
on a fixed grid. Write $k_i(m)$ for the distinct prime counts in these
bands. For a vector $\mathbf k$, put $k=\sum k_i$, $\Delta=k-uT$.
Let
\[
    \mu=\bigotimes_i{\rm Pois}(u h_i),\qquad
    (X,Y)=(U+V,U+V'),
\]
where all components of $U,V,V'$ are independent Poisson variables with
means $z^2h_i,zh_i,zh_i$ respectively. Both marginals are $\mu$.
For our partition, the joint estimate of Ford \cite[Theorem 3]{ford}
takes the following form.
\begin{equation}\label{eq:count}
 \frac1N\#\{m\ge N/L^2:\ m\le N,\ \mathbf k(m)=\mathbf k\}
 \ll L^{-\eta}e^{a\Delta}\mu(\mathbf k)\sum_i k_i/h_i .
\end{equation}
To see this, bound~$1$ by $2\log m/L$ and delete an exact prime power
$P^v\parallel m$ in band~$i$. For a fixed remainder $r'$, the
logarithmic sum over such powers is $\ll N/r'$ because
$\sum_{P^v\le y}v\log P\ll y$. Bounding the remaining harmonic sum by
factorials for unordered distinct factors and
$\sum_{v\ge1}P^{-v}=1/(P-1)$ gives at most an absolute constant times
$L^{-1}\bigl(\prod_i h_i^{k_i}/k_i!\bigr)\sum_i k_i/h_i$, independent
of the number of bands.

Let $A$ retain the vectors with $|\Delta|\le C n$,
all prefix deviations $\sum_{i\le j}(k_i-u h_i)\le C n$ and
\begin{equation}\label{eq:cut}
                 |k_i-u h_i|\le n\sqrt{u h_i}\qquad(1\le i\le r).
\end{equation}
We will use $h_i\gg n^{20}$. The last exclusions have probability
$O(e^{-c n^2})$ under $\mu$ by the Poisson tail bound. On the terminal
range the multiplier $e^{a\Delta}\sum k_i/h_i$ is at most exponential
in $n$. Hence \eqref{eq:count} and \eqref{eq:dual} show the excluded
$x$-mass is $o(1)$. The first two conditions follow on the set in
\eqref{eq:wall}, increasing $C$ by a constant using Mertens' theorem.
Write $\pi(\mathbf k)$ for the $x$-mass of the class on $m\ge N/L^2$,
restricted to $A$, and
\[
                 f(\mathbf k)=\pi(\mathbf k)e^{b\Delta}/\mu(\mathbf k).
\]
In particular $\sum\pi\ge1/2$.

For any nonnegative finitely supported $g$ test \eqref{eq:dual} with
$w_c=\mu_{\rm Mob}^2(c)z^{\omega(c)}g(\mathbf k(c))$.
Its divisor sum for $m$ is precisely
$(1+z)^{k(m)}\E[g(U)\mid X=\mathbf k(m)]$ by binomial thinning.
The squared denominator is bounded by
$\exp(z^2\sum h_i)\E g(U)^2$, allowing all squarefree products and
using the factorial bound band by band.
As $2bu=\eta+z^2$, this gives
$\E[f(X)g(U)]\ll\sqrt{R\,\E g(U)^2}$.
Take $g(U)=\E[f(X)\mid U]$, which has finite support. We obtain
\begin{equation}\label{eq:vari}
 R\gg \E f(X)f(Y)
      \ge \CC(A)\left(\E_\mu f^\sg\right)^{2/\sg}.
\end{equation}

For uniform weight on $d=NL^{-\eta}T^{-s+o(1)}$ rows,
\eqref{eq:count} gives $f(\mathbf k)\le T^{s+o(1)}e^{(a+b)\Delta}$
on $A$. Thus $\E_\mu f^\sg\ge T^{-s(1-\sg)-o(1)}$ by summing
$\pi e^{b\Delta} f^{\sg-1}$ over positive entries.
For general weights, apply Cauchy--Schwarz within each class followed
by \eqref{eq:count} and \eqref{eq:dual} to obtain
\[
   \sum_{\mathbf k}\mu(\mathbf k) f(\mathbf k)^2 e^{-(a+2b)\Delta}
                       \ll R T^{o(1)}.
\]
H\"older with $\theta=b/(a+2b)$ gives
$\tfrac12\le\E_\mu f e^{-b\Delta}
 \le(\E_\mu f^\sg)^{1-\theta}(RT^{o(1)})^\theta$.
Substitution in \eqref{eq:vari} now yields respectively
\begin{equation}\label{eq:transferC}
  R\ge T^{-2s/q-o(1)}\CC(A),\qquad R^D\ge T^{-o(1)}\CC(A).
\end{equation}

\subsection{Two ends and one middle count}
Fix an integer $h>K$ and an integer $m\ge1$, put $\tau=h/2^m$ and
\[
 t_i=n^{26} e^{i\tau}\quad (0\le i\le k_0\,2^m),\qquad
 k_0=\left\lfloor h^{-1}\log\frac{T}{n^{32}}\right\rfloor .
\]
Use cumulative harmonic lengths $t_i$ from the left and from the right,
rounding to the nearest prime boundary and keeping the middle as one
band. Rounding changes each length by $O(1)$. For fixed $h,m$, every
band has length at least $n^{24}$ for large $N$, and
$k_0 h=n-O_h(\log n)$.
Let $A_L,A_R$ retain on the left and right the cutoffs \eqref{eq:cut}
and the one-sided barrier at their respective grid points, with
deviation at most $C'n$ above the mean on the left or below it on the
right (traversed backwards). They contain the projections of $A$, since
a reversed prefix deviation is the total deviation minus the
complementary prefix deviation and is therefore at least $-2Cn-O(1)$.

We claim that
\begin{equation}\label{eq:middle}
          \CC(A)\ \gg\ T^{1/q}n^{-2/\sg}\CC(A_L)\CC(A_R).
\end{equation}
For any test on $A$, retain the layer of a single total $k$ with maximal
$\sg$-mass, losing at most a factor $O(n)$ in that mass without
increasing the numerator. On this layer, the two end vectors determine
the middle count. By \eqref{eq:cut} each end total deviates from its
mean by $O(n\sqrt{r T/n^6})=o(\sqrt T)$, so the middle count also stays
within $o(\sqrt T)$ of its mean. Its marginal probability is
$O(T^{-1/2})$, while its joint probability at any two such counts is
$\gg T^{-1}$ (summing the shared Poisson count within $\sqrt T$ of its
mean and applying Stirling's formula). Viewing the layer test as a test
on both ends (zero on disallowed combinations) and applying
Lemma~\ref{lem:product} gives
\[
 \CC(A)\gg T^{-1}(T^{-1/2})^{-2/\sg}n^{-2/\sg}\CC(A_L)\CC(A_R),
\]
which is \eqref{eq:middle} since $1/\sg-1=1/q$.

\subsection{Relative comparison with Gaussian increments}\label{sec:relative}
For either end $I=L,R$ we prove
\begin{equation}\label{eq:end}
                     \liminf_{h\to\infty}\liminf_{m\to\infty}\liminf_{N\to\infty}\frac{\log\CC(A_I)}{n}\ge\lambda ,
\end{equation}
where the grid is made sufficiently fine after taking the arithmetic
limit. More precisely the lower bound for each fixed $h,m$ is the
right side of \eqref{eq:grid}.

Replace each Poisson count by a Gaussian of the same mean and variance,
rounded to the nearest integer, allowing negative integers outside
the retained cells. Use correlation $\rho$ for the pairs. On the
retained cells the ratios of single and double cell probabilities
to their Poisson counterparts are $1+o(1)$ even after taking the
product over all bands. Here is a justification for the double case.
For a single band of length $H$, the joint probability at $i,j$ equals
\[
    \sum_v p_{z^2 H}(v)\,p_{zH}(i-v)\,p_{zH}(j-v)
\]
where $p_\ell$ denotes a Poisson mass. In $|v-z^2H|\le n^2\sqrt H$
replace each factor by its normal density at that integer using
Stirling, with uniform relative error $O(n^6/\sqrt H)$. The omitted
Poisson tail is $O(e^{-c n^4})$, negligible even relative to
$H^{-1}e^{-O(n^2)}$, a lower bound for the target bivariate normal
density. The product of normal densities, divided by its integral in $v$,
is itself a normal density of variance comparable to $H$, centered within
$O(n\sqrt H)$ of $z^2H$ by completing the square. Replacing its full
integral by a unit Riemann sum costs $O(H^{-1/2})$ by total variation.
Truncating the sum has exponentially small cost. Integration over the
unit cells changes the target density by relative $O((1+n)/\sqrt H)$.
The one-dimensional assertion follows directly from Stirling. Since
$r=O(n)$ and $H\gg n^{24}$, all these comparisons are multiplicative
with relative error $o(1)$.

Lift a nonnegative test by making it constant on the corresponding
Gaussian cells. The centered, unrounded Gaussian increments can be
realized as increments of Brownian motion with variance rate $u$
at the actual harmonic cut points, and with pair correlation $\rho$.
At the prefix times the unrounded total has the required one-sided
bound with an extra error $O(r)$ from rounding. We may instead use
increments at the exact $t_i$ from the displayed grid, with the same
centering as before and with variance $u(t_i-t_{i-1})$ (first variance
$u t_0$). On a cell the log density changes by $O((1+n^2)/H)$, since
each length changes by $O(1)$ and the standardized deviations are
$O(n)$. The centered increments here are the original unrounded
variables minus their original means. This replacement also preserves
both integrals within a factor $1+o(1)$.

Let $H_i$ be the actual band lengths and $G_i$ the unrounded
variables after this change of variance, with means $uH_i$.
Set $t_{-1}=0$ and
\[
       Z_j=\pm\frac{\sum_{i=0}^j(G_i-uH_i)}{\sqrt{u t_j}} .
\]
Take the minus sign at the left end and the plus sign at the right.
The resulting sequence has covariance $e^{-\tau |i-j|/2}$ and
cross-covariance $\rho e^{-\tau |i-j|/2}$, exactly those of the
stationary OU pair. The triangular change of variables is invertible,
so the lifted test is a function of the observed $Z_j$. Its support
lies above the wall $-\delta_N$, where
$\delta_N=(C'n+r/2)/\sqrt{u t_0}$.
If $\epsilon_N=O_{h,m}(n^6/\sqrt{\min_i H_i})$ bounds the absolute
logarithmic error for either law on each band, taking infima gives
\[
 \CC(A_I)\ge e^{-(1+2/\sg)r\epsilon_N}J_{k_0,h,m}(\delta_N).
\]
Here the infimum on the right allows all grid tests. For fixed $h,m$,
both $r\epsilon_N$ and $\delta_N$ tend to zero with $N\to\infty$.
Apply \eqref{eq:grid} and use $k_0 h/n\to1$.
Then send $m\to\infty$ and $h\to\infty$ in \eqref{eq:free} and
\eqref{eq:grid}. This proves the asserted iterated lower bound.
The arithmetic estimates hold for every fixed grid, so
\eqref{eq:middle} and \eqref{eq:transferC} imply
\[
         V_N\ge L^\eta T^{s_*-o(1)},\qquad
        1+\mathcal E_N(d)\ge T^{\kappa-Ds-o(1)} .
\]
Here $R>T^B$, omitted at the start, gives these bounds immediately
by choosing $B>\kappa+2|s|+1$. The additional lower bound $1$ is automatic.

\section{Building integer rows from near-optimal events}\label{sec:build}
Fix $\ep>0$ and use the event of Lemma~\ref{lem:restart}, keeping
its $h,\delta,M_0$ fixed while $N\to\infty$. Put
\[
       p_1=-h^{-1}\log P,\qquad p_2=-h^{-1}\log Q,\qquad
       \lambda_F=2p_1/\sg-p_2\le\lambda+\ep .
\]
Use the exact harmonic clock on the primes up to $N$, placing successive
intervals of lengths $1/P'$ in prime order, where $P'$ denotes a prime.
The total length is $S=T+O(1)$, and the time through the primes up to $y$
is $\log\log y+O(1)$ for $2\le y\le N$. Place a mark for each prime factor
at its interval and interpolate counts linearly between consecutive
interval boundaries. For a squarefree product $r$ of these primes,
a Poisson process of rate $\ell$ on this clock assigns its exact
zero--one occupation vector the unconditional probability
\begin{equation}\label{eq:pois}
                 e^{-\ell S}\ell^{\omega(r)}/r.
\end{equation}
The linear interpolation uses just those occupations and is additive
across different colors.

Choose
\begin{equation}\label{eq:k}
  k=\left\lceil uT+\frac{1/2+2p_1-s+\ep}{a}\,n\right\rceil,
  \qquad \Delta=k-uT,\qquad v=k/S .
\end{equation}
We construct squarefree $m\in(N/2,N]$ with exactly $k$ prime factors.
All conditions on increments below refer to this interpolated process.
The single-path calculation uses rate $u$. For the paired calculation
the shared and separate rates are $z^2,z,z$, so each marginal has rate
$u$ and the correlation of the counts is $\rho$.

\subsection{The blocks}
Put $l_0=\sqrt n$, $J=n^6$, and take
\[
   m_0=\left\lfloor h^{-1}\log\frac{S}{4l_0}\right\rfloor .
\]
From each end use successive distances $l_i=l_0e^{ih}$,
$0\le i\le m_0$, rounded to prime boundaries on that side.
We use the same symbols on either end, with the rounding understood.
The two end regions each have length between $c_h T$ and $T/4+O(1)$.
All blocks are independent under the Poisson law. Within the left end
use the sign minus for centered count increments going forward.
Within the right end use the sign plus for centered increments going
backwards (counts contained in a final interval). Thus both signs
measure distance in the direction favorable to the upper wall.

For a block $[l_i,l_{i+1}]$ in its own orientation and with count
increment $D_i(t)$ up to distance $l_i+t$, form the path
\[
  B_i(w)=\pm\frac{D_i(t)-ut}{\sqrt{u l_i}},\qquad
  t=(l_{i+1}-l_i)\frac{w}{e^h-1},\quad 0\le w\le e^h-1.
\]
The laws converge uniformly across these blocks to Brownian motion (and
correlated Brownian motion of correlation $\rho$ for pairs), since
$l_i\to\infty$, $(l_{i+1}-l_i)/l_i=e^h-1+o(1)$, and Donsker's invariance
principle applies to the unit increments of each independent Poisson
process. Linear interpolation introduces an error bounded by the largest
number of jumps in any interval of length~$2$ divided by $\sqrt{l_i}$,
which tends to zero in probability by an exponential tail bound over
$O_h(l_i)$ intervals; the same holds in reverse order. Thus $B_i\in F$
has probability $P+o(1)$ per block, and by the null-boundary property
requiring both paths to stay within $O(1/\sqrt{l_i})$ of $F$ has
probability at most $Q+o(1)$ per paired block (and at most $P+o(1)$ for
a single enlarged path), uniformly for fixed $F$.

\paragraph{Margins.}
If the signed centered count at distance $l_i$, divided by $\sqrt{u l_i}$,
is at least 1, \eqref{eq:margin} ensures it stays at least $\delta/2$
in these local square-root units throughout the block and ends at least 1
at the next boundary. More explicitly, if the initial standardized value
is $x$, the value within the block is
$(x+B_i(w))/\sqrt{1+t/l_i}$.
At the next boundary it is bounded above by
$\theta_h x+O_h(1)$ for some fixed $\theta_h<1$.
Iterating, the contribution of an initial unstandardized height
$O(l_0)$ to the final standardized height is $O(l_0/\sqrt T)$,
by the telescoping product of the square-root ratios.

\subsection{Single-path cost and exact size}
Require zero points in the left buffer of length $l_0$.
In the right buffer require $\lceil u l_0+2\sqrt{u l_0}\rceil$ points,
and zero in the very last $4\log n$ units (round this cutoff to a prime
boundary). The probability of both conditions is at least
$\exp(-O(l_0))=T^{-o(1)}$ by the Poisson formula. They supply the
initial standardized heights required above. Now require $F$ on all
$2m_0$ blocks. This costs $T^{-2p_1+o(1)}$, since $m_0h=n-O_h(\log n)$.

Require a total of $k-1$ marks, leaving a prescribed count in the
central interval of length $\asymp T$. Conditional on the end
configurations, that count is within $O_h(\sqrt T)$ of its mean
by the margin bounds. Its probability is $\gg_h T^{-1/2}$ by Stirling.
Let $A(t)$ be the total interpolated count up to time $t$.
At both boundaries of the central interval the straight line
$(k-1)t/S$ exceeds $A(t)$ by at least $c_h'\sqrt T$ for large $T$,
since $k-uS=O(n)$ and each exposed end has length $\gg_h T$.
Conditional on its total, the middle process is the count of independent
uniform points; by Donsker's empirical process theorem, the centered
empirical count scaled by the square root of its sample size converges
to a Brownian bridge, which gives positive probability to every uniform
ball about zero. Checking at bin endpoints extends this to the
interpolated counts, so with probability bounded away from zero the
middle path stays within $c_h'\sqrt T/2$ of the affine interpolation
between its boundary values. Together these events have probability at
least
\begin{equation}\label{eq:massrow}
                         T^{-1/2-2p_1+o(1)} .
\end{equation}

We may require that no bin has repeated marks. On the leftmost allowed
prime we have $\log\log P'\ge l_0-O(1)$, so the unconditional union
bound for repeats on allowed bins is $\ll\sum_{P'\ {\rm allowed}}(P')^{-2}
\ll_A T^{-A}$ for every fixed $A$ and large $T$.
For each integer $j$ require that all bins whose right endpoints belong
to $[j,j+1)$ together contain at most $n^2$ marks. Their total length
is at most $3/2$. Violations have superpolynomially small probability
in $T$ by the Poisson tail and a union bound over $O(T)$ intervals.
This restriction depends only on the occupations. Since the final $4\log n+O(1)$ units are empty, the product
$r$ of the marked primes satisfies
\[
             \log r\ll L n^2\sum_{j\ge 4\log n-O(1)}e^{-j}=o(L).
\]
Adjoin a prime in $(N/(2r),N/r]$. This is possible in
$\gg N/(rL)$ ways by the prime number theorem, uniformly, and the
adjoined prime is uniquely recoverable as the largest factor.
The resulting labels $m$ have total $k$, and all exposed block paths
are within $O(1/\sqrt{l_i})$ of $F$, since adding one factor changes
any count increment by at most one.
By \eqref{eq:pois} and \eqref{eq:massrow} the number of such rows is
\[
 \gg \frac NL e^{uS}u^{-(k-1)}T^{-1/2-2p_1+o(1)}
       =N L^{-\eta}T^{-s+\ep+o(1)}>d .
\]
Take any $d$ of them to form $B$. The bounds of the next section
hold for the whole family and hence for this choice of $B$.

For later use write $A_m$ for the full interpolated count of $m$.
There is a constant $c_F>0$ such that
\begin{equation}\label{eq:marginall}
 \begin{aligned}
 A_m(t)&\le vt+O(l_0+1) &&(0\le t\le S),\\
 A_m(t)&\le vt-c_F\sqrt{\min(t,S-t)}
                       &&(J\le t\le S-J).
 \end{aligned}
\end{equation}
For the second inequality use the block margins and the central bridge,
absorbing $O(n)$ since $\sqrt J=n^3$. For the first, on the left
$t\le J$ the slope change costs only $O(nJ/T)$, and on the right
$S-t\le J$ use the terminal equality and the same bound on that end.
Inside a buffer the possible loss is $O(l_0)$.

\section{Bounding all off-diagonal pairs}\label{sec:upper}
It suffices to estimate
\[
   G^*(B)=\sum_{m,m'\in B,\ m\ne m'}(m,m')/\sqrt{mm'}\ge E^*(B)/N.
\]
For a pair write $m=cr_1,m'=cr_2$ with $c=(m,m')$, so that $c,r_1,r_2$
are squarefree and pairwise coprime. To bound $1/\sqrt{r_1 r_2}$ by
dyadic size we remove at most two primes from each row. Together with
the adjoined prime, each increment shifts by at most~$3$, so every fully
observed block path stays within $3/\sqrt{u l_i}$ of $F$ regardless of
which primes were deleted.

\paragraph{Small common factor.}
Suppose $c\le\sqrt N$. We have $N/(2c)<r_i\le N/c$ for $i=1,2$.
Use $\log r_1\log r_2/L^2\gg1$ and remove one prime from each
by expanding the logarithms. For remainders $b_1,b_2$ their
logarithmic prime sums are bounded by $O(N/(cb_i))$. As
$1/\sqrt{r_1r_2}\le2c/N$, this leaves $O(N e^{-2T})$ times a harmonic
sum with weights $1/(cb_1b_2)$. The two counts for $cb_i$ equal $k-1$.
By \eqref{eq:pois}, use rates $z^2,z,z$ for $c,b_1,b_2$. Retain the
necessary count and block constraints, and bound the occupation
sum by the unrestricted Poisson probability of those constraints.
The prefactor including the rate correction is
\begin{equation}\label{eq:pairfactor}
   \ll N e^{-2T}z^{-2(k-1)}e^{(2z+z^2)S}
          \ll NL^{-\eta}e^{2(a+b)\Delta}.
\end{equation}
There are $2m_0$ independent paired blocks. Their cost is at most
$(Q+o(1))^{2m_0}=T^{-2p_2+o(1)}$. Given everything outside the
central interval, the two required remaining counts have probability
$O(T^{-1})$, by conditioning on the common count and bounding the
two independent Poisson atoms. This gives the required paired cost
$T^{-1-2p_2+o(1)}$.

\paragraph{Large common factor.}
When $c>\sqrt N$ put $U<r_1\le2U$ with $U=1,2,4,\ldots$, $U<\sqrt N$.
Both $r_i>1$ because the rows are distinct and in the same dyadic interval.
We have $r_2\asymp U$, $c\asymp N/U$.
Set $j=\sum_{P'\le4U}1/P'=\log\log(4U)+O(1)$.
All primes of either $r_i$ occur by time $j$.
Use $\log c\log r_1\log r_2/(L e^{2j})\gg1$ and expand, removing
one prime from each factor. The argument includes $U=1$, since $r_i\ge2$.
For fixed remainders $c',b_1,b_2$ the removed primes are at most
$N/(Uc')$, $4U/b_1$ and $4U/b_2$, respectively. The remainders and
the three primes determine the ordered pair and the choices in the
logarithmic expansion. Dropping the remaining restrictions and using
Chebyshev gives a product of prime sums of order at most
$NU/(c'b_1b_2)$. The factor $O(1/U)$ from the summand
leaves $O(N e^{-T-2j})$ times the harmonic sum.

The two count paths after deletion have the same total $k-2$.
They agree in all increments after $j$, so their totals up to $j$
are equal, say $l$. Up to $j$ take the three rates $z^2,z,z$.
After $j$ take only the common rate $u$. For fixed $l$ the prefactor
is at most a constant times
\begin{align}
 &N e^{-T-2j}z^{-2l}u^{-(k-2-l)}
                 e^{(2z+z^2)j+u(S-j)}\notag\\
 &\hspace{1em}\ll NL^{-\eta} e^{a\Delta} e^{-j}
                   \exp((a+2b)(l-uj)).
                   \label{eq:factor}
\end{align}
Here $2z+z^2-u=z$ and $(a+2b)u=1-z$.
There are $O(e^i)$ dyadic $U$ with $i\le j<i+1$.
For each $U$ the sum over $l$ is bounded geometrically by the
largest permitted exponential. All the following probability bounds
are uniform in $l$ since we can drop that count constraint after
recording its deterministic upper bound.

\begin{itemize}
\item If $J\le j\le S-J$, then by \eqref{eq:marginall}
$l-uj\le O(n)-c_F n^3$. Even bounding the probability by one
and summing $O(T)$ unit ranges costs less than any fixed negative
power of $T$ after the factor $NL^{-\eta}$ is removed.
\item If $j<J$, then $l-uj\le o(n)$. Retain only the complete
blocks after $j$ and the terminal count of one path. At most
$O_h(\log n)$ blocks are lost since $J=n^6$. The retained blocks
all use a single shared process. The central interval also uses this
process, with an atom $O(T^{-1/2})$. The cost is at most
$T^{-1/2-2p_1+o(1)}$.
\item If $j>S-J$, then $l-uj\le\Delta+o(n)$. Retain only the
complete blocks before $j$ and both terminal counts, dropping at most
$O_h(\log n)$ blocks. The central interval and the retained blocks
are paired. The cost is at most $T^{-1-2p_2+o(1)}$.
\end{itemize}
In the two end ranges $O(J+1)=T^{o(1)}$ unit intervals suffice.
Combining both common-factor cases gives
\begin{equation}\label{eq:G}
 G^*(B)\ \ll\ NL^{-\eta}\left(
 e^{a\Delta}T^{-1/2-2p_1+o(1)}
     +e^{2(a+b)\Delta}T^{-1-2p_2+o(1)}\right).
\end{equation}
By \eqref{eq:k} the first term divided by $d$ is $T^{\ep+o(1)}$.
For the second the exponent after division is
\[
  s+\frac2\sg(1/2+2p_1-s+\ep)-1-2p_2
     =\frac1q+2\lambda_F-Ds+2\ep/\sg .
\]
Take $N\to\infty$ at fixed event, then $\ep\downarrow0$.
This proves the upper bound in \eqref{eq:mix}. Taking $s=s_*$
and using uniform weights on the constructed rows gives
\[
       T_N\le (N/d)(1+G^*(B)/d)\le L^\eta T^{s_*+o(1)}.
\]
Since $2V_N\le T_N$, the lower bound in Section~\ref{sec:arithmetic}
now proves Theorem~\ref{th:main}, apart from the numerical enclosure
established in Section~\ref{sec:numeric}.

\let\mixlean\speclean
\section{Prescribed row counts and the sparse side}\label{sec:sparse}

\ifdefined\mainpaper
In this section we prove Theorem~\ref{th:mixed}. Write
$r_0=2/q=2b/a$, so $D=1+r_0$. We now estimate the off-diagonal
term itself, including when \eqref{eq:mix} has exponent zero.
\else
Write $L=\log N$, $T=\log L$ and $n=\log T$ as before.
Put $r_0=2/q=2b/a$ and $D=1+r_0$. We will prove the following
single formula for the excess itself, with $s_*=\kappa/D$.
\begin{equation}\label{eq:curve}
 \mathcal E_N(d)=T^{\Phi(s)+o(1)},\qquad
 \Phi(s)=
 \begin{cases}
     \kappa-Ds & s<s_*,\\
     -(s-s_*)/(1-\eta)& s\ge s_*.
 \end{cases}
\end{equation}
\fi
Throughout, $d=d_N$ is any integer sequence with
$d=NL^{-\eta}T^{-s+o(1)}$. This is equivalent to
$(\log(N/d)-\eta T)/n\to s$. In particular $2\le d\le N$
eventually. For each such $N$ the minimum is attained since the admissible
family is finite. Two distinct rows $i,j$ already give the equal products
$i\cdot j=j\cdot i$ in distinct cells, so the logarithm of the excess
is well defined for all large $N$.

\paragraph{Sampling down to a prescribed row count.}
The uniform-weight lower bound and the row construction already give
$1+\mathcal E_N(d)=T^{(\kappa-Ds)_++o(1)}$. For $s<s_*$ the positive
exponent makes dropping the~$1$ harmless, whereas for $s=s_*$ this only
gives an upper exponent of~$0$ for $\mathcal E_N(d)$; we treat its lower
bound together with $s>s_*$. For $1\le d'\le d$ with $d>1$, choosing a
uniform $d'$-subset from a minimizing set of $d$ rows retains each
ordered pair of distinct rows with probability $d'(d'-1)/(d(d-1))$, so
some $d'$-subset has normalized excess at most the expectation
$(d'-1)\mathcal E_N(d)/(d-1)\le(d'/d)\mathcal E_N(d)$; combining with
the trivial case $d=1$ gives
\begin{equation}\label{eq:samplemixed}
       \mathcal E_N(d')\le(d'/d)\mathcal E_N(d).
\end{equation}
\mixlean{Gal.Mixed.sample,\quad mixed\_convergence,\quad dense\_excess\_limit}

\subsection{A moving cutoff on the original prime grid}

Assume $s>s_*$, put $\xi=(s-s_*)/(1-\eta)$ and write $H=\xi n$.
Keep the harmonic clock $S(y)=\sum_{p\le y}1/p$ and let $Y$ be the
first prime with $S(Y)\ge H$, so $H\le S(Y)<H+1$.
Choose $h$ and $F$ as in Lemma~\ref{lem:restart}, with marginal and
paired probabilities $P_1,P_2$. Set
$p_i=-h^{-1}\log P_i$, so that $(2+r_0)p_1-p_2\le\lambda+\ep$.
We first fix a real displacement $\alpha$.

Use the single-path construction on the \emph{original} clock
with $k_0=\lceil uT+\alpha n/a\rceil$, before excluding repeats or
large products. Writing $A(t)$ for the interpolated count of the $k_0-1$
marks up to harmonic time $t$, we have uniformly across this family
\[
                    A(S(Y))=uH+O_{F,\xi}(\sqrt n).
\]
For sufficiently large $N$, $Y$ falls inside the left block region:
if the block containing $S(Y)$ starts at $l_i$, contraction between
restarts bounds the unscaled deviation at $l_i$ by
$O_F(\sqrt n+\sqrt{l_i})$, and across the block it moves by at most
$\sqrt{u l_i}\,\|B_i\|_\infty$, where $\|B_i\|_\infty\le 1+M_0 e^{h/2}$
on $F$ and $l_i\le S(Y)<H+1$.

Fix a value $t_0$ of $A(S(Y))$ carrying at least an inverse polynomial
in $n$ of the family mass, and erase all marks at primes up to $Y$,
keeping each projected vector once. Since the probabilities of all
erased low coordinates sum to at most~$1$, requiring zero marks up to
$Y$ costs at most a factor $e^{uS(Y)}$ in reciprocal probability. The
new target total after completion is
\[
             k=k_0-t_0=u(T-H)+\alpha n/a+O(\sqrt n).
\]
In the pair estimates we keep on each end only the blocks with
$i\ge\lfloor8\log n/h\rfloor+1$ (losing $O_h(\log n)$ blocks), so every
retained block and the central interval lie strictly above the erased
prime range.
\mixlean{Gal.Thin.cut\_count,\quad select\_layer,\quad restrict\_raw}

After trimming unit-interval occupations, the final empty interval still
controls the product, and repeated marks are negligible because $Y$
exceeds every fixed power of $T$. Eventually $k\ge2$, so the prefix
product exceeds $Y$, the completing prime exceeds the prefix product,
and every completed row is squarefree with all prime factors greater
than $Y$. Relative to the original row bound, the Poisson weight shift
and the reduced total decrease the logarithmic count by
$(1+a)uH+O(\sqrt n)=(1-\eta)H+O(\sqrt n)$.

Write two distinct completed rows in $(N/2,N]$ as $c r_1,c r_2$ with
$c=(m,m')$, so $r_1,r_2>1$. When $c\le\sqrt N$, all three colors have
no marks up to $Y$, contributing an extra factor
$\exp(-(2z+z^2)S(Y))$. For larger $c$, consider the original shells
$2^i<r_1\le 2^{i+1}$ and set $j=S(4\cdot2^i)=\log\log(4\cdot2^i)+O(1)$.
Because $r_1>1$ divides a completed row, it has a prime factor above
$Y$, so $4\cdot2^i>Y$ in every nonempty shell. Thus the same exact
three-color exclusion factor applies before switching to a common
process---a gain that depends on the prime support of each remainder
rather than on count perturbations alone.

For each projected vector take a preimage in the chosen layer.
The prefix count $l$ of the first remainder satisfies
$l\le A(j)-t_0+1$, since $j\ge S(Y)$, completion adds at most one mark,
and deletions only decrease counts. For $j\le n^6$, the left margin
gives $A(j)\le uj+o(n)$ and $t_0=uH+O(\sqrt n)$, so
$l-uj\le -uH+o(n)$; for $j\ge S(N)-n^6$, the terminal count and right
margin give $l-uj\le k-uT+o(n)$; in the interior, the margin absorbs
any fixed multiple of $n$ in the exponent. The logarithmic bound
therefore drops by $[au+(a+2b)u+2z+z^2]H$ in the early range and by
$[2(a+b)u+2z+z^2]H$ in the late and small-gcd ranges---both equal to
$(2-\eta)H$ up to $o(n)$---while the shell sum stays on the original clock.

More precisely, for each $\ep>0$ the resulting set $\mathcal B$ satisfies
\begin{align*}
 |\mathcal B| &\ge NL^{-\eta}T^{-1/2-2p_1+\alpha-(1-\eta)\xi-\ep},\\
 E^*(\mathcal B)&\le N^2 L^{-\eta}
 \left(T^{\alpha-1/2-2p_1-(2-\eta)\xi+\ep}
       +T^{(2+r_0)\alpha-1-2p_2-(2-\eta)\xi+\ep}\right),
\end{align*}
absorbing constant and subpower losses into $\ep$. Setting
$\alpha=1/2+2p_1-s_*+3\ep$ and using $s=s_*+(1-\eta)\xi$ gives
$|\mathcal B|>d$ for large $N$. By $Ds_*=\kappa=r_0/2+2\lambda$,
dividing $E^*(\mathcal B)$ by $Nd$ bounds both terms by
$T^{-\xi+O(\ep)+o(1)}$. Sampling down to $d$ rows and letting
$\ep\downarrow0$ gives the sparse upper bound in \eqref{eq:curve}.
\mixlean{Gal.Thin.construct\_paired,\quad Gal.Thin.offer,\quad Gal.Mixed.sparse\_upper}

\subsection{A common set of avoided primes}

Fix $s\ge s_*$ and suppose that along a subsequence we have
\begin{equation}\label{eq:beta}
      E^*(B)\le Nd\,T^{-\beta},\qquad |B|=d,\quad \beta>0
\end{equation}
for a fixed $\beta$; we will show $\beta\le (s-s_*)/(1-\eta)$.
The uniform probability on $B$ satisfies
$W(\ind_B/d)\le (N/d)(1+2T^{-\beta})$.
Fix $\ep>0$ and apply the lower-bound grid of Section~\ref{sec:arithmetic}
for this budget, fixing the mesh before sending $N\to\infty$. Starting
each geometric grid at $n^{26}$ with
$\lfloor h^{-1}\log(T/n^{32})\rfloor$ blocks of length $h$ gives a
coloring of the primes up to $N$ with $r\le n^2$ colors whose widths
satisfy
\[
 h_i=\sum_{p\ \mathrm{of\ color}\ i}\frac1{p-1}\in[n^{24},T].
\]
At least $d/2$ rows have distinct-prime count vectors $v$ in a common
set $V$ satisfying the prefix barriers of Section~\ref{sec:arithmetic}
and, for some fixed $A$,
\[
 \Delta_v=\sum_i v_i-uT,\qquad
 |\Delta_v|\le An,\qquad |v_i-uh_i|\le n\sqrt{uh_i}.
\]
Let $\mu$ be the product of Poisson laws of means $uh_i$ and $J$ the
paired law with common and private means $z^2 h_i,zh_i,zh_i$. By the
profile comparison of Section~\ref{sec:arithmetic}, the cost $\CC(V)$
satisfies $\CC(V)\ge T^{\kappa-\ep}$.
\mixlean{Gal.Removed.select}

Set $F=\beta+2$ and $P_0=\lceil T^F\rceil$. Passing to a subset $R$ of
the retained rows of size $\gg_\ep d$, we can find a fixed bound $G$, a
scale $\gamma\in[0,G]$ (which may depend on $N$), a set $O$ of primes,
and a prime divisor $q_m\mid m$ for each $m\in R$ such that
\begin{align*}
  H&=\sum_{p\in O}\frac1{p-1},\qquad |H-\gamma n|\le\ep n,\\
  m&\ge N/T^C,\qquad p\nmid m\ (p\in O),\qquad
  q_m>T^F,\quad \log q_m\le T^{\gamma+\ep},
\end{align*}
where $C,G$ depend only on the budget.

To construct $R$, note that for $\sqrt N\le m\le X\le N$ and
$\omega(m)\le uT+An$, the number of integers avoiding a set of primes
$p\le N$ of harmonic mass $H$ is
\[
                    \ll X L^{-\eta} T^{aA} e^{-uH}.
\]
To see this, insert $\log m\ge L/2$ into the sum of $u^{\omega(m)}$,
expand over prime powers, and remove one power; the remaining harmonic
Euler product is at most $\exp(u(T+O(1)-H))$, and multiplying by
$\exp(a(uT+An))$ gives the bound. Discarding $m<N/T^C$ therefore costs
$o(d)$ for large $C$ (with $m<\sqrt N$ trivial). Above $P_0$, partition
the primes into successive intervals of harmonic mass $\ep n/3+O(1)$,
stopping after a large fixed number of intervals so that avoiding their
union also costs $o(d)$. Grouping the remaining rows by the first
interval hit and keeping one class gives $\gamma=j\ep/3$ (for $j$
skipped intervals), $O$ their union, and a prime $q_m$ in interval
$j+1$. Since the harmonic sum up to $P_0$ is $O_F(\log n)$, Mertens'
estimate yields $\log q_m\le T^{\gamma+\ep}$. Finally, adjoin a prime in
$(N/2,N]$ to $O$ to ensure $H>0$; no retained row is divisible by it
since every retained row has at least two distinct prime factors.
\mixlean{Gal.ScaleClass.select}

\subsection{The gain from one empty color}

Assign the primes in $O$ to a new color and append a zero coordinate to
each $v\in V$, obtaining $V'$. The old widths become $h_i-g_i$, where
$g_i$ is the mass removed from color $i$ ($\sum g_i=H$ and
$0\le g_i\le n^2$ eventually), while keeping the original centering
$uT$. Writing $\mu',J'$ for the new laws and identifying labels via the
zero extension, we have uniformly on $V'$
\begin{equation}\label{eq:emptycolor}
 \mu'_v\le e^{-uH+1}\mu_v,\qquad
 J'_{vw}\ge e^{-(2z+z^2)H-4}J_{vw}.
\end{equation}
For any color $i$, a Poisson atom of mean $t h_i$ at $k$ changes in
logarithm by $t g_i+k\log(1-g_i/h_i)$; for $t\in\{u,z,z^2\}$ and
$|k-th_i|\le 2n^2\sqrt{h_i}$, the inequalities
$-g_i/(h_i-g_i)\le\log(1-g_i/h_i)\le-g_i/h_i$ together with
$h_i\ge n^{24}$ keep the absolute change at most $1/n^2$ for large $n$.
For the paired atom, restricting the shared count to within
$n^2\sqrt{h_i}$ of $z^2h_i$ puts both private counts in the scalar
range and discards at most $1/(2n^2)$ of the atom by the relative tail
estimate from Section~\ref{sec:relative}, leaving a factor of at least
$e^{-4/n^2}$ per old color. Multiplying across colors and including the
exact zero-count factors in the new color gives \eqref{eq:emptycolor}.

Since $2/\sg=2+r_0$, taking the infimum over tests yields
\begin{equation}\label{eq:gainmixed}
 \CC'(V')\ge e^{g_* H-(6+r_0)}\CC(V)
       \ge T^{\kappa+g_*\gamma-3\ep},\qquad
 g_*=z^2+r_0 u=r_0(1-\eta)-\eta,
\end{equation}
where $0<g_*<1$. Appending the zero coordinate also ensures that every
count is at most twice its new width, even when $H$ is small.
\mixlean{Gal.Removed.scalar\_shift,\quad pair\_shift,\quad Data.cost}

\subsection{Two divisor estimates without the diagonal}

Let $\pi_v$ be the fraction of rows of $R$ having extended type $v$
(normalized by $d$), so $\sum\pi_v\ge T^{-\ep}$ for large $N$. Set
\[
 f_v=\pi_v e^{b\Delta_v}/\mu'_v,\qquad
 M_2=\sum_v\pi_v^2 e^{-a\Delta_v}/\mu'_v,\qquad
 Q=\sum_{v,w} f_v J'_{vw} f_w.
\]
The profile counting estimate \eqref{eq:count} gives
\[
 \pi_v\le T^{s+2\ep}e^{a\Delta_v}\mu'_v,\qquad
 M_2\le T^{s+2\ep},\qquad \|f\|_\infty\le T^{O(1)},
\]
since the harmonic product for widths $h_i'$ is
$\prod_i (h_i')^{v_i}/v_i!$ (with the empty coordinate contributing~$1$),
which after dividing by $L$ is $L^{-\eta}e^{a\Delta_v+O(1)}\mu'_v$, and
the logarithmic factor is $O(1+\sum_i v_i/h_i')=O(n^2)$.

For any family of incidences $(m,c)$ with $m\in R$ and $c\mid m$, let
$t_c$ be the number of selected rows at $c$. Because distinct rows
$m,m'$ have at least $(m,m')$ coincidences (taking multiples of the
reduced column pair up to $(m,m')$), expanding $(m,m')=\sum_{c\mid(m,m')}\varphi(c)$ gives
\begin{equation}\label{eq:off}
               E^*(B)\ge\sum_c\varphi(c)t_c(t_c-1).
\end{equation}

\paragraph{Removing one marked prime.}
Selecting $c=m/q_m$ for each $m\in R$ gives
$\sum\varphi(c)t_c^2\le E^*(B)+dN/T^{\beta+2}$. Let $t_{v,c}$ count
assignments from rows of extended type $v$. We claim that
\[
 \sum_{c:\ t_{v,c}>0}\frac1{\varphi(c)}
       \le L^{-\eta}T^{\gamma+2\ep}e^{a\Delta_v}\mu'_v.
\]
The values $\log c$ lie in an interval of length at most
$C n+T^{\gamma+\ep}$ with $c\ge\sqrt N$ for large $N$. Applying the
logarithmic count on each unit interval in $\log c$ (using
$2\log c\ge L$) and bounding the harmonic sum over the full recolored
prime set up to $N$ gives the count estimate on each unit interval
(since the empty color has count zero, only its positive width is
needed). If $q_m^2\mid m$, the profile of $c$ equals $v$; otherwise it
drops by~$1$ in a single nonempty color $i$, multiplying the factorial
product by $v_i/h_i'\le2$, so summing over possibilities costs only a
polynomial in $n$. Moreover, $c/\varphi(c)\ll\log(2T)$ by Mertens'
estimate up to $\lceil2T\rceil$ and $\omega(c)\le 2T$ for larger primes.
All subpower factors are absorbed into $T^\ep$.

Applying Cauchy--Schwarz to $d\pi_v=\sum_c t_{v,c}$ with weight
$\varphi(c)$ and summing over $v$ (using $\sum_v t_{v,c}^2\le t_c^2$)
gives $M_2\le T^{s+\gamma-\beta+4\ep}$, and hence
\begin{equation}\label{eq:normtail}
 M_2\le T^{t+4\ep},\qquad t=\min(s,s+\gamma-\beta).
\end{equation}
\mixlean{Gal.Off.compatible\_div,\quad range\_bound,\quad first\_cauchy}

\paragraph{All squarefree divisors.}
Write $U$ for the shared Poisson vector, $X$ for the first marginal, and
$g(U)=\E[f(X)\mid U]$ (extending $f$ by zero), so $Q=\E g(U)^2$. By
H\"older's inequality,
$\sum\pi_v\le(\sum\mu'_v f_v^\sg)^{1/(2-\sg)}
 M_2^{(1-\sg)/(2-\sg)}$,
which combined with \eqref{eq:gainmixed}, \eqref{eq:normtail},
$r_0\le1$, and $\sum\pi_v\ge T^{-\ep}$ gives
\[
 \CC'(V')\Big(\sum_v\pi_v\Big)^{2D}\le Q M_2^{r_0},
 \qquad Q\ge T^{\kappa+g_*\gamma-r_0t-12\ep}.
\]
In particular, $Q\ge T^{-O(1)}$.

Now select every squarefree divisor of each retained row, and put
$w_c=z^{\omega(c)}g(v(c))$ on squarefree $c\le N$ with color vector
$v(c)$ (and zero otherwise). Binomial thinning and the harmonic
factorial bound on reciprocal totients give
\[
 \sum_c w_ct_c=d e^{buT}Q,\qquad
 \sum_c w_c^2/\varphi(c)\le e^{z^2(T+O(1))}Q .
\]
Meanwhile, the mean bound for $z^\omega$ and $z-1<-\eta$ give
\[
    \sum_c w_c\ll T^{O(1)} N L^{z-1}=o(d e^{buT}Q).
\]
Applying Cauchy--Schwarz to $\sum w_c(t_c-1)_+$ and using
$(t_c-1)_+^2\le t_c(t_c-1)$ in \eqref{eq:off} with $2bu-z^2=\eta$
yields
\[
 d^2 Q\le 4E^*(B)e^{-\eta T+O(1)},\qquad
 Q\le T^{s-\beta+2\ep}.
\]
\mixlean{Gal.Off.second\_projection,\quad quadratic\_transfer,\quad Gal.Removed.transfer}

\paragraph{Optimizing the scale.}
Comparing the two bounds on $Q$ gives
\[
 \kappa-Ds-\eta\gamma+
 r_0\max\{(1-\eta)\gamma,\beta-\eta\gamma\}
 \le -\beta+14\ep .
\]
The left side has slope $-D\eta<0$ for $\gamma<\beta$ and $g_*>0$ for
$\gamma>\beta$, so evaluating at its minimizer $\gamma=\beta$ yields
$D(1-\eta)\beta\le Ds-\kappa+14\ep$. Since this bound is independent of
both the mesh and $\gamma$, letting $\ep\downarrow0$ rules out any
subsequence in \eqref{eq:beta} with $\beta>(s-s_*)/(1-\eta)$ and proves
\eqref{eq:curve}, including at $s=s_*$.

For any fixed $C>0$, the integer parts of $NL^{-\eta}T^{-s}$ at
$s=s_*+\ep$ and $s=s_*-\ep$ have excess tending to $0$ and $\infty$,
respectively. By \eqref{eq:samplemixed} they bracket $d_C(N)$, giving
$d_C(N)=NL^{-\eta}T^{-s_*+o(1)}$.
\mixlean{Gal.Removed.envelope,\quad Gal.Sparse.beta\_bound,\quad Gal.Mixed.full\_curve}

\subsection{A finite comparison with the row capacity}
The proof of Theorem~\ref{th:mixed} determines the capacity on the
exponent scale. For a unit budget one can also compare it directly
with $V_N$, with explicit constants for every $N$.

\begin{proposition}[Finite comparison]\label{pr:budget}
Let $d_1(N)$ be the largest number of rows satisfying $E^*(B)\le N|B|$.
For each $N\ge1$,
\[
              \frac{N}{64 V_N}\le d_1(N)\le\frac{3N}{V_N}.
\]
Consequently the normalized logarithms
$(\log V_N-\eta T)/n$ and $(\log(N/d_1(N))-\eta T)/n$
differ by $o(1)$.
\end{proposition}
\begin{proof}
For a feasible set of size $d$, test $V_N$ with uniform weights.
The diagonal contributes $N/(2d)$. Each off-diagonal kernel entry
$N(i,j)/(i+j)$ is at most twice the corresponding integer count.
This gives $V_N\le 3N/d$. Conversely, take any probability vector $x$.
By \eqref{eq:dual}, removing all coordinates with $x_i>8 W(x)/N$
loses mass at most $1/4$. Retain each remaining row independently
with probability $t x_i$, where $t=N/(32W(x))$.
The expected number of retained rows is at least $3t/4$.
The expected number of off-diagonal coincidences is at most
$2t^2 W(x)$ by the kernel bound before taking the floor.
Some realization has $|B|-E^*(B)/N\ge t/2$.
It is feasible, and taking the infimum over the original weights
gives the claim.
\end{proof}

\section{Certified numerical bounds}\label{sec:numeric}

We use finite Gaussian grids to prove
\begin{equation}\label{eq:decimal}
\begin{gathered}
  0.54280225098761<\lambda<0.54505231372410,\\
  0.819638059961<s_*<0.822094344657 .
\end{gathered}
\end{equation}
All decimal constants here are exact rationals. Recall
$q=a/b$, $\sigma=q/(q+1)$, $\rho=z/(1+z)$,
$\kappa=1/q+2\lambda$ and $s_*=\kappa/(1+2/q)$.
Here $z$ is the positive critical root, $u=z(1+z)$,
$a=-\log u$ and $b=\log(1+z)$.
The verified calculation uses
\[
\begin{aligned}
 2.4035969165210994&<q<2.4035969165211000,\\
 0.70619317606441930&<\sigma<0.70619317606441936,\\
 0.262158188435040355&<\rho<0.262158188435040358.
\end{aligned}
\]
In particular $1.5016476<\kappa<1.5061542$.

\subsection{Stationary monitoring and one-step comparison}
For a positive integer $h$, consider two stationary Ornstein--Uhlenbeck
paths on $[0,h]$ with correlation $\rho$: in each copy the standard
normal initial draw and subsequent innovations are independent, and
both share a common component of weight $\sqrt\rho$ plus independent
private components of weight $\sqrt{1-\rho}$. Put
\[
 \mathcal M(g)=\E g(X)^\sg,\qquad
 Q(g)=\E g(X)g(Y).
\]
Let $J_h$ be the infimum of $Q/\mathcal M^{2/\sg}$ over bounded nonnegative
observable tests supported on strict positivity throughout $[0,h]$ with
$\mathcal M(g)>0$, and recall $C_h$ from \eqref{eq:value} (fixed start~$1$ and
terminal value $>1$), with $\lambda=\inf_{h\ge1}\log C_h/h$.

We have $\log J_h/h\to\lambda$. For the upper bound, restrict the
stationary start to $>1$ and apply a restarted test on the innovations,
paying a fixed factor. For the lower bound, delete starts above $h+1$;
by H\"older's inequality the lost $\sg$-mass is at most
$Q(g)^{\sg/2}\exp(-(1-\sg)(h+1)^2/2)$, which is negligible relative to
$\mathcal M(g)$ whenever the quotient is $e^{O(h)}$. Raising the retained starts
to $h+1$ and applying Lemma~\ref{lem:product} to the initial coordinate
reduces to the free-terminal price from height $h+1$, whose exponential
rate is at least $\lambda$ by the same initial-height comparison as in
Section~\ref{sec:compute} (the means after time $4\log h$ remain at
most~$1$ for large $h$).
\speclean{Gal.Spectral.stationary\_limit}

On the dyadic mesh $t=2^{-m}$ put $d=h2^m+1$. One transition step maps
$x$ to
\[
             X'=e^{-t/2}x+\sqrt{1-e^{-t}}\,Z ,
\]
with $Z\sim N(0,1)$ (and the corresponding correlated bivariate
innovation for pairs). Write $\mathcal L=\tfrac12(\partial^2-x\partial)$
in one dimension and
\[
 \mathcal L_\rho=\tfrac12(\partial_{xx}+2\rho\partial_{xy}
                  +\partial_{yy}-x\partial_x-y\partial_y)
\]
in two dimensions.

On a compact interval or rectangle $D$, let $V$ be continuous and let
$w$ be smooth and strictly positive with $\mathcal L w<(V-E)w$. Then
for all sufficiently small $t$, uniformly on $D$,
\begin{equation}\label{eq:specstep}
 e^{-tV(x)}\E_x[\ind_D(X')w(X')]\le e^{-tE} w(x).
\end{equation}
Since the differential inequality has uniform slack on $D$, for any
$\ep>0$ the degree-two Taylor polynomial at $x$ majorizes
$\ind_D(x+v)w(x+v)$ after adding $\ep|v|^2+C_\ep|v|^4$ (positivity makes
zero extension outside $D$ harmless nearby, while the quartic term
dominates far away). The Gaussian increment has mean $-tx/2+O_D(t^2)$,
second moment matrix $t\Sigma+O_D(t^2)$ (where $\Sigma$ is the
innovation covariance), and fourth moment $O_D(t^2)$, so taking $\ep$
small enough gives \eqref{eq:specstep}. For the reversed
inequality below, the trial function vanishes at both endpoints and is
nonpositive immediately outside $D$, so subtracting the same Taylor
error yields the minorant.

Iterating \eqref{eq:specstep} bounds
$\E\bigl[\prod_{i=0}^{d-1}\ind_D(X_i)e^{-tV(X_i)}\bigr]$ by a constant
times $e^{-Eh}$ (bounding the terminal weight by a multiple of $w$ on
$D$ and integrating $w$ against the stationary initial law); the
reversed inequality follows once the terminal weight is minorized by a
positive multiple of the nonnegative trial function.
\speclean{Gal.SpecHermite.iterate\_product,\quad Gal.SpecWedge.Strict.exists\_schur}

\subsection{Lower bound by a finite Gaussian inverse}
Take $d_0=0.0218$, $c_0=1.23830$, $p_0=2.3$ and set
\[
 \gamma=\sqrt{1/4-qd_0},\qquad
 A=\frac{c_0\gamma^{3/2}}{\sqrt2 q},\qquad
 E_0=\gamma(p_0+1/2)-1/4-\gamma c_0^2/4 .
\]
For a sampled path of length $d$, put
$V_0(X)=\exp(t\sum_i(AX_i-d_0X_i^2/2))$.
For any bounded nonnegative measurable sampled test $g$ supported on
$[0,M]^d$ with $\mathcal M(g)>0$, an inverse $f$ of conditional Gaussian
averaging satisfies
\[
 \E[g(X)V_0(X)]=\E[f(Z)\E(g(X)\mid Z)],
\]
where $Z$ is the common Gaussian input. By Cauchy--Schwarz and H\"older,
\begin{equation}\label{eq:specdual}
 \frac{Q(g)}{\mathcal M(g)^{2/\sg}}\ge
 \frac{\big(\E[\ind_{[0,M]^d}(X)V_0(X)^{-q}]\big)^{-2/q}}
      {\E f(Z)^2},
\end{equation}
with $Q$ and $\mathcal M$ evaluated under the original sampled Gaussian law.
\speclean{Gal.Spectral.Dual.bound,\quad Gal.Spectral.box\_bound}

\paragraph{Exact inversion.}
Diagonalize the covariance of $\sqrt t\,X$ in an orthonormal basis; its
entries are $t e^{-t|i-j|/2}$, each row sum is at most
$t+2t/(e^{t/2}-1)\le5$, and it is positive definite by the triangular
innovation representation. Let $r$ be a mode variance and $w$ the
corresponding coordinate of the vector with all entries $\sqrt t$, and
put $D_\pm=\rho+(\rho\pm1)d_0r>0$. On this mode, the inverse factor at
the common component $z_0$ is
\[
 \sqrt{\rho/D_-}\exp\left(-\frac{(1-\rho)A^2w^2r}{2D_-}
            +\frac{Aw\sqrt\rho}{D_-}z_0-\frac{d_0}{2D_-}z_0^2\right).
\]
Conditional on the observed mode $x_0$, the common mode is normal with
mean $\sqrt\rho\,x_0$ and variance $(1-\rho)r$. Direct Gaussian
integration shows that the inverse factor has conditional mean
$e^{Awx_0-d_0x_0^2/2}$ given $x_0$, while its unconditional second
moment under $z_0\sim N(0,r)$ is
$\rho(D_-D_+)^{-1/2}\exp((1+\rho)A^2w^2r/D_+)$. Multiplying over
all modes and transforming back gives the exact factorization
\begin{align*}
 \E f^2&=Z_t(c_-,0)Z_t(c_+,B),\\
 Z_t(c,b)&=\E\exp\left(t\sum_i(-cX_i^2/2+bX_i)\right),\\
 c_\pm&=(\rho\pm1)d_0/\rho,\qquad B=A\sqrt{2(1+\rho)/\rho},
\end{align*}
which avoids inverting an infinite-dimensional operator.
\speclean{Gal.Spectral.gridModes,\quad Gal.Spectral.Modes.inverse\_sq}

\paragraph{The two full-line costs.}
For both pairs $(c,b)$ above and every $\alpha_0$ strictly greater than
\[
            g(c,b)=\tfrac12\left(\tfrac12-\sqrt{1/4+c}
                              +\frac{b^2}{1/4+c}\right),
\]
we have $Z_t(c,b)\le C e^{\alpha_0 h}$ for all sufficiently small $t$,
with $C$ independent of $h$ and $t$. Choose
$-1/2<k<\sqrt{1/4+c}-1/2$ close to the right endpoint, set
$l=b/(k+1/2)$, and take $W(x)=e^{lx-kx^2/2}$. After dividing by $t$, the
coefficients of $x^2,x,1$ in the logarithm of the weighted one-step
ratio converge to
\[
             (k^2+k-c)/2,\qquad b-(k+1/2)l,\qquad(l^2-k)/2 .
\]
The first is negative, the second vanishes, and the third lies strictly
below $\alpha_0$, yielding a uniform one-step bound at rate
$\alpha'<\alpha_0$. When $c<0,b=0$, the growing function $W$ already
dominates the terminal weight for small $t$. When $c>0$, add a small
positive constant to $W$: outside the bounded set where
$-cx^2/2+bx>\alpha_0$ the constant satisfies the comparison directly,
and inside it the extra term is absorbed by the slack
$\alpha_0-\alpha'$. Both initial integrals are finite, so the total
exponential cost is at most
\[
 G=g(c_-,0)+g(c_+,B)
   =\frac{1-\sqrt{1/4+c_-}-\sqrt{1/4+c_+}}2
            +\frac{(1+\rho)A^2}{\rho/4+(1+\rho)d_0}.
\]
\speclean{Gal.SpecWhole.full\_bound,\quad Gal.Spectral.inverse\_ceiling}

\paragraph{A positive half-line supersolution.}
For the numerator of \eqref{eq:specdual}, take
$V(x)=q(Ax-d_0x^2/2)$, $y=\sqrt{2\gamma}\,x+c_0$, $\zeta=y-c_0$,
$b_\zeta=\zeta+69/20$, and
\begin{align*}
 P(\zeta)&=1+800000\zeta+889521\zeta^2+315179\zeta^3+36185\zeta^4,\\
 F(\zeta)&=P(\zeta)b_\zeta^{-17/10},\qquad
 w(x)=e^{x^2/4-y^2/4}F(\zeta).
\end{align*}
The polynomial identity
\begin{align*}
 -4000000 b_\zeta^{37/10}(F''-yF'+p_0 F)
 ={}&23866482+57346006\zeta+87191113\zeta^2\\
   &+210372018\zeta^3+9260010\zeta^4+416646600\zeta^5
\end{align*}
implies $\mathcal L w<(V-E_0)w$ on $[0,\infty)$ by the chain rule.
Since $w$ is bounded away from zero on $[0,\infty)$ and satisfies
$w(x)\le10^8e^{x^2/4}$, applying \eqref{eq:specstep} on $[0,M]$ (with
$t$ small depending on $M$) gives a bound $C e^{-hE_0}$ whose prefactor
$C$ is independent of $M$, because the terminal weight is at most $e$
for small $t$ and $w$ is integrable against the standard normal law on
$[0,\infty)$.
\speclean{Gal.SpecHermite.polynomial\_identity,\quad grid\_moment}

\paragraph{Return to the continuous rate.}
Fix $h$ and an event of positive probability on the driving innovations
whose path from $1$ stays strictly positive and ends above $1$, with
marginal and paired probabilities $P_1,P_2$. Pick a compact subset $K$
of mass at least $P_1/2$. On the dyadic grid, accept an innovation
vector if it lies in the projection of $K$; by compactness and path
continuity the inverse images decrease to $K$, so for fine grids the
marginal probability is at least $P_1/2$ and the joint probability is at
most $2P_2$. Requiring also a stationary start in $[1,2]$ multiplies the
marginal mass by $\PP(1\le X_0\le2)$ and only lowers the joint mass,
while keeping all projected paths inside $[0,M]^d$ for a fixed $M$
depending on $K$ and $h$. Applying \eqref{eq:specdual} on a sufficiently
fine grid gives, for every $\ep>0$,
\[
      \log(P_2/P_1^{2/\sg})
        \ge (2E_0/q-G-\ep)h-O_\ep(1),
\]
uniformly in $h$. For large $h$, the dyadic level selection in the proof
of Lemma~\ref{lem:restart} yields an event with log quotient at most
$\log C_h+\ep h$. Sending $h\to\infty$ and then $\ep\downarrow0$ gives
\[
           \lambda\ge 2E_0/q-G>0.54280225098761 .
\]
\speclean{Gal.Spectral.rate\_of\_floor,\quad analytic\_lower}

\subsection{The upper bound on a common compact interval}
On a compact interval $D=[a_1,M]\subset(0,\infty)$, set $\tau=0.23$ and
\[
        g_t(X)=\ind_{\{X_i\in D\ \forall i\}}
                   \exp\left(-\tau t\sum_{i=0}^{d-1}X_i\right).
\]
The denominator uses potential $\tau\sg x$ and the paired numerator uses
$\tau(x+y)$ on $D^2$. We will prove, uniformly in $h$ and all
sufficiently small dyadic $t$,
\[
      \E g_t^\sg\ge c e^{-E_1 h},\qquad
      \E g_t(X)g_t(Y)\le C e^{-E_2 h}
\]
on the same interval $D$, with $E_1=0.74863202141$ and
$E_2=1.57513815762$.

\paragraph{A compactly supported subsolution.}
Set $a_1=10^{-8}$, $b_1=0.162424430495\ge\tau\sg$,
$k_1=4.4$, $r_1=4.65$, $y=x-a_1$, and
\begin{align*}
 P_1(y)={}&10000000000y+12710854252y^2+6232058731y^3\\
           &+1492593498y^4+176000899y^5+8208095y^6+1386y^7-127y^8.
\end{align*}
Since $P_1(y)/y^8$ is strictly decreasing on $y>0$ and changes sign on
$[1,1000]$, it has a unique positive root $y_0\in[1,1000]$; set
$M=a_1+y_0$. On $D=[a_1,M]$, define
$w_1(x)=e^{-2b_1x}(y+r_1)^{-k_1}P_1(y)$, which is positive in the
interior and vanishes at both endpoints. Writing $v_1=y+r_1$, the
polynomial
\begin{align*}
 &v_1^2 P_1''-(2k_1 v_1+(x+4b_1)v_1^2)P_1'\\
 &\qquad+\left(k_1(k_1+1)+k_1(x+4b_1)v_1+(2E_1+4b_1^2)v_1^2\right)P_1
\end{align*}
has eleven strictly positive coefficients in $y$. Dividing by $v_1^2$
and multiplying by $e^{-2b_1x}v_1^{-k_1}$ gives
$2(\mathcal L w_1+(E_1-b_1x)w_1)>0$ on $[a_1,M]$, including at the
endpoints. Extending $w_1$ by zero outside $D$, iterating the reversed
one-step inequality, and using $b_1\ge\tau\sg$ yields the denominator
lower bound.
\speclean{Gal.SpecLine.algebra,\quad strict,\quad denominator}

\paragraph{A positive supersolution on the wedge.}
Whiten the two coordinates $X,Y$ by
\[
     U=\frac{X+Y}{\sqrt{2(1+\rho)}},\qquad
     V=\frac{X-Y}{\sqrt{2(1-\rho)}},\qquad
     R=\sqrt{U^2+V^2},
\]
and set $\xi=U/R$. On the positive quadrant,
$\sqrt{(1-\rho)/2}<\xi\le1$. Choose
\[
    a_2=0.607388595,\quad b_2=0.365426239,\quad v=1.71105,
\]
and write $x=R/(7+R)$ and $s=(\xi-a_2)/(1-a_2)$ for the compactified
radial and angular coordinates. Then $0<x<1$, $0<s\le1$, and
$b_2 R\xi<\tau(X+Y)$. Take $w_2=R^v F(x,s)$ with
\[
 F(x,s)=\sum_{i=0}^{36}\sum_{j=0}^{6}c_{ij}
        x^i(1-x)^{36-i}s^{j+1}(1-s)^{6-j},
\]
where the 259 positive integers $c_{ij}$ (with the binomial
normalization included) are listed in \texttt{Gal/WedgeDef.lean} and in
\path{certificates/wedge-coefficients.csv} as triples $(i,j,c_{ij})$.
Putting $D_R=x(1-x)\partial_x$ and $H_b=-\mathcal L_\rho+b_2 R\xi$, the
chain rule gives
\begin{align*}
 \frac{2R^2}{R^v}(H_b-E_2)w_2
   ={}&-(v+D_R)^2F
        -(1-s)\left(s+\frac{1+a_2}{1-a_2}\right)F_{ss}
        +\left(s+\frac{a_2}{1-a_2}\right)F_s\\
      &+R^2\big((v-2E_2)F+D_RF\big)
          +2 b_2 R^3\big(a_2+(1-a_2)s\big)F .
\end{align*}
Multiplying by $(1-x)^3$ and substituting $R=7x/(1-x)$ yields a
polynomial of bidegree $(41,8)$ whose denominator divides
$392611405\cdot10^{18}$; in the unnormalized Bernstein basis, 375 of its
378 coefficients are strictly positive and the remaining three vanish
(independently verified by \texttt{wedge\_certificate.py}).
Nonnegativity of this residual together with the strict potential bound
$b_2 R\xi<\tau(X+Y)$ gives the strict supersolution inequality on $D^2$
without dividing by $s$ at the angular boundary. Since $w_2$ is positive
and smooth on $D^2$ (including along $X=Y$), iterating
\eqref{eq:specstep} proves the paired numerator bound.
\speclean{Gal.Wedge.supersolution,\quad generator\_identity,\quad solution\_strict}

\paragraph{From finite grids to continuous tests.}
Multiply $g_t$ by the indicator of continuous strict positivity on
$[0,h]$. This can only reduce the two-copy numerator, while for each
fixed $h$ the lost denominator mass tends to zero as $t\downarrow0$: any
continuous path lying in $D$ along infinitely many nested dyadic meshes
is everywhere at least $a_1>0$, and dominated convergence applies since
the weights are at most~$1$. Choosing $t$ small enough for each $h$ so
that the retained denominator is at least $(c/2)e^{-E_1 h}$, the
stationary rate limit gives
\[
      \lambda\le 2E_1/\sg-E_2<0.54505231372410 .
\]
Combining this with the lower bound and $s_*=(1+2q\lambda)/(q+2)$
proves \eqref{eq:decimal}.
\speclean{Gal.Spectral.mesh\_mass,\quad Gal.ou\_rate\_interval,\quad Gal.secondary\_interval\_fine}

\section{Future directions at the critical row count}\label{sec:future}
Put
\[
 M_N=NL^{-\eta}T^{-s_*},\qquad m_N=\lfloor M_N\rfloor,\qquad
 A_N=\frac{V_N}{L^\eta T^{s_*}} .
\]
Theorem~\ref{th:mixed} gives $\mathcal E_N(m_N)=T^{o(1)}$.
This leaves open a concrete question.

\medskip
\noindent\emph{Is $\mathcal E_N(m_N)$ bounded as $N\to\infty$?}
\medskip

\noindent
If it is bounded, does it converge, and if so, is the limit positive? The exponent alone permits growth or decay by
any fixed power of $\log T$. In particular the capacity estimate
$d_C(N)=M_N T^{o(1)}$ does not decide whether $d_C(N)\ge m_N$
eventually for some fixed $C$.

A useful first step would be to control the factor $A_N$ left
undetermined by Theorem~\ref{th:main}. Indeed, \eqref{eq:transfer}
and Proposition~\ref{pr:budget} give, for all large $N$,
\[
 \frac{m_N}{2M_N}A_N\le 1+\mathcal E_N(m_N),\qquad
 \frac{1}{64A_N}\le\frac{d_1(N)}{M_N}\le\frac{3}{A_N}.
\]
Thus unbounded $A_N$ would force unbounded critical excess. If
$A_N\to0$, then eventually $d_1(N)\ge m_N$, and sampling by
\eqref{eq:samplemixed} gives $\mathcal E_N(m_N)\le64 A_N\to0$.
When $A_N$ stays between two positive constants, the finite comparison
places $d_1(N)$ within a constant factor of $M_N$ but leaves the
location of $m_N$ relative to $d_1(N)$ undetermined.

The proof identifies two sources of loss on this finer scale. In
\eqref{eq:middle} we retain a single total count among $O(n)$
possibilities. In the converse construction we approximate the
optimal path cost by a fixed block event before sending $N$ to
infinity. A sharper analysis would need to control the contribution
of neighboring counts and the error in the block cost on a common
scale.

\appendix
\section{Formal verification and reproducibility}\label{sec:lean}
The accompanying Lean~4 project proves Theorems~\ref{th:main}
and~\ref{th:mixed}, Proposition~\ref{pr:budget}, and the numerical
enclosure \eqref{eq:decimal} using the same path law and arithmetic
definitions as in the text. Below we map the main components to Lean
declarations and note where the formal proof replaces asymptotic tools
by finite estimates.

\paragraph{Path model and lower bound.}
\texttt{Gal.Tensor} and \texttt{Gal.Kernel} establish the finite and
common-input product identities (Section~\ref{sec:gauss}). The path
model represents independent unit Brownian innovations on canonical
continuous path space with time change $e^t-1$ ($0\le t\le1$),
constructed via Kolmogorov extension and continuous modification on
quaternary grids. Each unit innovation is recovered from the OU path as
$\sqrt{1+v}\,X(i+\log(1+v))-X(i)$, and a measurable right inverse for
the mixing map ensures that every admissible test is a measurable
function of the observed path under the evaluation $\sigma$-algebra.
Rescaling bounded nonnegative tests into $[0,1]$ preserves the ratio,
and multiplying by $\ind_{A_h}$ removes null exceptions without
affecting either integral.

The arithmetic modules verify the totient expansion, prime harmonic sum
bounds, the counting estimate \eqref{eq:count}, both H\"older transfers,
Proposition~\ref{pr:budget}, and the uniqueness of the critical
parameters. For the lower bound, the formal proof fixes a long block and
a fine mesh first, controls atypically high block starts uniformly in
the mesh, and applies a relative local limit estimate for the joint
Poisson kernel. The external client \texttt{CheckProfile.lean} expands
the profile comparison (\texttt{Gal.canonical\_profile}) and the lower
power bound (\texttt{Gal.secondary\_lower}).

\paragraph{Construction and limits.}
Combining the upper construction \texttt{Gal.canonical\_upper} with the
lower bound gives Theorem~\ref{th:main} and \eqref{eq:value}, with
\texttt{CheckUpper.lean} expanding the infima and normalization
independently.
\leanref{Gal.small\_gal\_limits,\quad Gal.small\_gal\_formula}
Instead of invoking Donsker's invariance principle and the prime number
theorem (Sections~\ref{sec:build}--\ref{sec:upper}), the formal proof
takes a compact core on each fixed block and controls a common
enlargement under both Gaussian laws via a finite-mesh relative local
limit estimate, a fourth-moment bound between mesh points, a Poisson
bridge for the central count, and a dyadic prime count for completion.

\paragraph{Numerical enclosure.}
The grid comparisons of Section~\ref{sec:numeric} prove
\eqref{eq:decimal}, and \texttt{CheckSpectral.lean} checks the exact
rational endpoints for $\lambda$ and $s_*$.
\leanref{Gal.ou\_rate\_interval,\quad Gal.secondary\_interval\_fine}

\paragraph{Prescribed row counts.}
In \texttt{Gal/MixedResult.lean}, the moving cutoff
(\texttt{Gal.Thin.offer}) and converse (\texttt{Gal.Removed.envelope})
prove Theorem~\ref{th:mixed} and \eqref{eq:curve}.
\texttt{CheckMixed.lean} expands the ordered count, attainment, and
capacity maximum, while \texttt{Gal.Mixed.main\_results} combines both
theorems, the $s_*$ bounds in \eqref{eq:decimal}, and the capacity law.
\leanref{Gal.Mixed.theorem\_two,\quad Gal.Mixed.full\_curve,\quad Gal.Mixed.main\_results}

\paragraph{Reproduction and code.}
The repository \url{https://github.com/tianqitang1/small-gal-sums} hosts
the Lean sources (pinned to Lean 4.36.0 and a fixed mathlib revision in
\texttt{lake-manifest.json}) and all 259 wedge coefficients. From the
repository root, run
\texttt{lake exe cache get \&\& bash verify.sh}
to build the library, audit all public theorem declarations in
\texttt{Gal} (allowing only \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}), and run the four
statement checks; run \texttt{lake env bash replay.sh} for a per-module
kernel replay. Independently of Lean, running
\texttt{python3 certificates/wedge\_certificate.py}
checks the CSV table against \texttt{Gal/WedgeDef.lean} and verifies the
wedge polynomial in exact rational arithmetic. The article and data are
licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}, and the
code under AGPL-3.0-only.

\paragraph{Use of generative AI.}
Generative AI tools, including OpenAI Codex, were used extensively
for literature search, proof exploration, numerical certificates, Lean
formalization, and drafting. The author takes full responsibility for
all claims and references.

\begingroup
\small
\pdfbookmark[1]{References}{bibrefs}

\endgroup
\end{document}